\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,patterns,calc}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\usepackage{enumitem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Sone}{S^1}
\newcommand{\Stwo}{S^2}
\newcommand{\Stwop}{S^2_+}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\II}{\mathrm{II}}

\title{\textbf{L\'opez's (2002/2025) Sharp Threshold Problem for Constant Mean Curvature Graphs Has a Negative Answer}}
\author{Dave Goel}
\date{\small \href{https://doi.org/10.5281/zenodo.24909343}{December 6, 2026, 23:36 UTC}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/PUBEN.QPOIR}{mathpreprints.org/PUBEN.QPOIR}}

\begin{document}
\maketitle

\begin{abstract}
Let $\Omega \subset \R^2$ be a bounded convex domain and fix $H \in \R \setminus \{0\}$. Problem~4.1 of Rafael L\'opez's 2025 open-problems survey (growing out of Ripoll (2001) and L\'opez (2002)) asks whether the classical zero-boundary Dirichlet problem for graphs of constant mean curvature~$H$ always admits a solution under each of the sharp round-disk thresholds on area ($|\Omega|H^2 < \pi$), perimeter ($L(\Omega)|H| < 2\pi$), or diameter ($\diam(\Omega)|H| < 2$). We resolve Problem~4.1 completely in the negative. Explicit real-analytic strictly convex domains satisfy all three strict disk bounds simultaneously yet admit no classical solution, and even near-circular ellipses of area strictly below $\pi/H^2$ refute the area threshold. More generally, we establish a sharp first-order solvability dichotomy around the unit disk via an exact positive-kernel identity, proving that every smooth non-circular first-order deformation of the unit disk immediately loses classical solvability at fixed area. Our non-existence proof uses shifted-origin radial-graph projection and classical elliptic regularity alone, with no geometric measure theory. On the positive side, a golden-ratio coarea height bound raises the guaranteed convex-domain area existence threshold by $45.4\%$, from $\pi/2$ to $0.72711697\ldots\,\pi$, and a slice-adapted barrier certifies existence whenever the circumradius satisfies $R_{\mathrm{circ}}(\Omega)|H| < 0.87792173\ldots$, surpassing the prior $\sqrt{3}/2 \approx 0.866025$ bound imposed by the classical half-cylinder height ceiling $1/(2|H|)$.\hspace{0.2em}\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_lopez-2002-2025-cmc-graph-thresholds/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-06, 23:36 UTC} --- v1.03: \href{https://doi.org/10.5281/zenodo.24909343}{doi:10.5281/zenodo.24909343} (latest \href{https://doi.org/10.5281/zenodo.24909342}{24909342}) $\cdot$ \href{https://github.com/david44hello/paper_lopez-2002-2025-cmc-graph-thresholds/tree/v1.03}{GitHub v1.03} $\cdot$ \href{https://hexagonmath.org/2612.00666}{Hexagon 2612.00666}
\item \textbf{2026-12-07, 08:34 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24921366}{doi:10.5281/zenodo.24921366} $\cdot$ \href{https://github.com/david44hello/paper_lopez-2002-2025-cmc-graph-thresholds/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-07, 22:59 UTC} --- v2.02: \href{https://doi.org/10.5281/zenodo.24957358}{doi:10.5281/zenodo.24957358} $\cdot$ \href{https://github.com/david44hello/paper_lopez-2002-2025-cmc-graph-thresholds/tree/v2.02}{GitHub v2.02}
\item \textbf{2026-12-23, 03:27 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25550612}{doi:10.5281/zenodo.25550612} $\cdot$ \href{https://github.com/david44hello/paper_lopez-2002-2025-cmc-graph-thresholds/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_lopez-2002-2025-cmc-graph-thresholds/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-07-000023} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-07-000023&version=1} registers 10 selected statements, for steps of Theorems 1.1 to 1.4, Lemmas 3.1 and 5.1, Appendix C, and the unit disk as an example, on tag \url{https://github.com/david44hello/paper_lopez-2002-2025-cmc-graph-thresholds/tree/v2.02/lean} ). 16 of 22 checked statements are proved unconditionally (explicit computations for Theorem~1.1, Lemmas~3.1 and~5.1, and Sections~4 and~7, the positive kernel in Theorem~1.2, the convex envelope and the constant in Theorem~1.3, the constants in Theorem~1.4 and Appendix~C, and single proof steps stated from earlier steps of this paper or from cited inequalities, namely for the height bound in Theorem~1.3, Lemma~2.1, Theorem~2.3, and Sections~1 and~6), and 6 (non-existence for both families in Theorem~1.1, the dichotomy in Theorem~1.2, and existence in Theorems~1.3 and~1.4 and in Appendix~C) are proved from estimates and solvability statements for the curvature equation that this paper proves by hand, in part from cited results, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorem~1.1, Theorem~1.2, Theorem~1.3, and Theorem~1.4 are not formalized as stated.}
\setcounter{footnote}{2}


\section{Introduction and Main Results}

Consider a soap film spanning a flat convex wire loop $\partial\Omega \subset \R^2$ under a steady pressure difference proportional to $H \in \R \setminus \{0\}$. When the film is a single-valued vertical graph $z = u(x)$ over the bounded convex domain $\Omega \subset \R^2$, equilibrium is governed by the zero-boundary Dirichlet problem for the prescribed constant mean curvature (CMC) equation:
\begin{equation}\label{eq:cmc}
\divg\!\left(\frac{Du}{\sqrt{1 + |Du|^2}}\right) = 2H \quad \text{in } \Omega, \qquad u = 0 \quad \text{on } \partial\Omega, \qquad u \in C^2(\Omega) \cap C^0(\overline{\Omega}).
\end{equation}

\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
    >=Latex,
    font=\small,
    prior/.style={fill=green!16!teal!12, draw=green!45!black, line width=0.8pt},
    newres/.style={fill=teal!55!green!68, draw=green!20!black, line width=1.2pt, postaction={pattern=north east lines, pattern color=green!15!black!55}},
    openbar/.style={fill=white, draw=gray!65, dashed, line width=0.75pt},
    disproved/.style={fill=red!65!black!82, draw=red!45!black, line width=1.05pt},
    imposs/.style={fill=red!10, draw=red!50!black, line width=0.75pt}
]

\begin{scope}[yshift=7.40cm]
  \node[anchor=west, font=\bfseries\large] at (-3.30, 4.95)
    {(A) BEFORE \normalfont\small (Prior 1996--2002 bounds vs.\ disk limits; Problem~4.1 targets at $1$)};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 3.60) {Area $|\Omega|H^2/\pi$};
  \filldraw[prior] (0.0, 3.24) rectangle (5.00, 3.96);
  \filldraw[openbar] (5.00, 3.24) rectangle (10.00, 3.96);
  \filldraw[imposs] (10.00, 3.24) rectangle (11.55, 3.96);
  \node[font=\footnotesize, text=green!30!black] at (2.50, 3.60) {Proved $< 0.500$ (Ripoll/L\'opez)};
  \node[font=\footnotesize\bfseries, text=gray!70!black] at (7.50, 3.60) {?\; Open: Prob.\ 4.1(1) ($< 1$)};
  \node[font=\footnotesize, text=red!65!black] at (10.775, 3.60) {Disks fail};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 2.58) {Perimeter $L|H|/(2\pi)$};
  \filldraw[prior] (0.0, 2.22) rectangle (8.66, 2.94);
  \filldraw[openbar] (8.66, 2.22) rectangle (10.00, 2.94);
  \filldraw[imposs] (10.00, 2.22) rectangle (11.55, 2.94);
  \node[font=\footnotesize, text=green!30!black] at (4.33, 2.58) {Proved $< \sqrt{3}/2 \approx 0.8660$ (L\'opez--Montiel '96)};
  \node[font=\footnotesize\bfseries, text=gray!70!black] at (9.33, 2.58) {?};
  \node[font=\footnotesize, text=red!65!black] at (10.775, 2.58) {Disks fail};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 1.56) {Diameter $\operatorname{diam}|H|/2$};
  \filldraw[prior] (0.0, 1.20) rectangle (8.66, 1.92);
  \filldraw[openbar] (8.66, 1.20) rectangle (10.00, 1.92);
  \filldraw[imposs] (10.00, 1.20) rectangle (11.55, 1.92);
  \node[font=\footnotesize, text=green!30!black] at (4.33, 1.56) {Proved $< \sqrt{3}/2 \approx 0.8660$ (L\'opez--Montiel + Cauchy)};
  \node[font=\footnotesize\bfseries, text=gray!70!black] at (9.33, 1.56) {?};
  \node[font=\footnotesize, text=red!65!black] at (10.775, 1.56) {Disks fail};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 0.54) {Circumradius $R_{\mathrm{circ}}|H|$};
  \filldraw[prior] (0.0, 0.18) rectangle (8.66, 0.90);
  \filldraw[openbar] (8.66, 0.18) rectangle (10.00, 0.90);
  \filldraw[imposs] (10.00, 0.18) rectangle (11.55, 0.90);
  \node[font=\footnotesize, text=green!30!black] at (4.33, 0.54) {Proved $< \sqrt{3}/2 \approx 0.8660$ (L\'opez--Montiel / $M = \tfrac{1}{2|H|}$ cap)};
  \node[font=\footnotesize\bfseries, text=gray!70!black] at (9.33, 0.54) {?};
  \node[font=\footnotesize, text=red!65!black] at (10.775, 0.54) {Disks fail};

  \draw[black!80, densely dashed, line width=1.1pt] (10.00, -0.08) -- (10.00, 4.22);
  \node[anchor=south east, font=\footnotesize\bfseries, text=black!85] at (9.90, 4.18) {Disk limit $= 1$};
  \node[anchor=south, font=\footnotesize\bfseries, text=red!65!black] at (10.775, 4.18) {$> 1$};
\end{scope}

\begin{scope}[yshift=0.0cm]
  \node[anchor=west, font=\bfseries\large] at (-3.30, 5.55)
    {(B) AFTER \normalfont\small (This paper: \textcolor{red!70!black}{\bfseries all 3 parts of Problem~4.1 DISPROVED} + \textcolor{green!35!black}{\bfseries new area \& circumradius bounds})};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 3.60) {Area $|\Omega|H^2/\pi$};
  \filldraw[prior] (0.0, 3.24) rectangle (5.00, 3.96);
  \filldraw[newres] (5.00, 3.24) rectangle (7.271, 3.96);
  \filldraw[openbar] (7.271, 3.24) rectangle (9.60, 3.96);
  \filldraw[disproved] (9.60, 3.24) rectangle (10.00, 3.96);
  \filldraw[imposs] (10.00, 3.24) rectangle (11.55, 3.96);
  \node[font=\footnotesize, text=green!30!black] at (2.50, 3.60) {Prior $< 0.500$};
  \draw[->, thick, green!25!black] (6.135, 4.46) -- (6.135, 4.02);
  \node[anchor=south, font=\footnotesize\bfseries, text=green!25!black, align=center] at (5.88, 4.48)
    {+45.4\% NEW ($0.7271$)\\[-1pt]\normalfont Theorem~1.3};
  \node[font=\scriptsize, text=gray!70!black] at (8.44, 3.60) {?\; $c^*_{\mathrm{area}}/\pi$ open};
  \filldraw[fill=white, draw=red!40!black, line width=0.8pt] (9.80, 3.60) circle (2.8pt);
  \node[font=\footnotesize, text=red!65!black] at (10.775, 3.60) {Disks fail};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 2.58) {Perimeter $L|H|/(2\pi)$};
  \filldraw[prior] (0.0, 2.22) rectangle (8.66, 2.94);
  \filldraw[openbar] (8.66, 2.22) rectangle (9.60, 2.94);
  \filldraw[disproved] (9.60, 2.22) rectangle (10.00, 2.94);
  \filldraw[imposs] (10.00, 2.22) rectangle (11.55, 2.94);
  \node[font=\footnotesize, text=green!30!black] at (4.33, 2.58) {Prior $\sqrt{3}/2 \approx 0.8660$ (unchanged)};
  \node[font=\footnotesize, text=gray!70!black] at (9.13, 2.58) {?};
  \filldraw[fill=white, draw=red!40!black, line width=0.8pt] (9.80, 2.58) circle (2.8pt);
  \node[font=\footnotesize, text=red!65!black] at (10.775, 2.58) {Disks fail};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 1.56) {Diameter $\operatorname{diam}|H|/2$};
  \filldraw[prior] (0.0, 1.20) rectangle (8.66, 1.92);
  \filldraw[openbar] (8.66, 1.20) rectangle (9.60, 1.92);
  \filldraw[disproved] (9.60, 1.20) rectangle (10.00, 1.92);
  \filldraw[imposs] (10.00, 1.20) rectangle (11.55, 1.92);
  \node[font=\footnotesize, text=green!30!black] at (4.33, 1.56) {Prior $\sqrt{3}/2 \approx 0.8660$ (unchanged)};
  \node[font=\footnotesize, text=gray!70!black] at (9.13, 1.56) {?};
  \filldraw[fill=white, draw=red!40!black, line width=0.8pt] (9.80, 1.56) circle (2.8pt);
  \node[font=\footnotesize, text=red!65!black] at (10.775, 1.56) {Disks fail};

  \node[anchor=east, font=\small\bfseries] at (-0.22, 0.54) {Circumradius $R_{\mathrm{circ}}|H|$};
  \filldraw[prior] (0.0, 0.18) rectangle (8.66, 0.90);
  \filldraw[newres] (8.66, 0.18) rectangle (8.779, 0.90);
  \filldraw[openbar] (8.779, 0.18) rectangle (9.60, 0.90);
  \filldraw[disproved] (9.60, 0.18) rectangle (10.00, 0.90);
  \filldraw[imposs] (10.00, 0.18) rectangle (11.55, 0.90);
  \node[font=\footnotesize, text=green!30!black] at (4.33, 0.54) {Prior $\sqrt{3}/2 \approx 0.8660$};
  \node[font=\footnotesize, text=gray!70!black] at (9.19, 0.54) {?};
  \filldraw[fill=white, draw=red!40!black, line width=0.8pt] (9.80, 0.54) circle (2.8pt);
  \node[font=\footnotesize, text=red!65!black] at (10.775, 0.54) {Disks fail};

  \draw[->, thick, red!75!black] (9.80, 4.46) -- (9.80, 4.02);
  \node[anchor=south, font=\footnotesize\bfseries, text=red!75!black, align=center] at (9.80, 4.48)
    {DISPROVED ($< 1$)\\[-1pt]\normalfont $\Omega_\alpha$ (Theorem~1.1)};

  \draw[black!80, densely dashed, line width=1.1pt] (10.00, -0.08) -- (10.00, 4.22);

  \draw[->, thick] (0.0, -0.08) -- (11.75, -0.08);
  \foreach \x in {0.0, 2.5, 5.0, 7.271, 8.66, 10.0} {
    \draw[thick] (\x, -0.08) -- (\x, -0.20);
  }
  \node[anchor=north, font=\footnotesize] at (0.0, -0.22) {$0$};
  \node[anchor=north, font=\footnotesize] at (2.5, -0.22) {$0.25$};
  \node[anchor=north, font=\footnotesize] at (5.0, -0.22) {$0.50$};
  \node[anchor=north, font=\footnotesize\bfseries, text=green!25!black] at (7.271, -0.22) {$0.727$};
  \node[anchor=north east, font=\footnotesize] at (8.60, -0.22) {$0.866$};
  \node[anchor=north, font=\footnotesize\bfseries] at (10.0, -0.22) {$1.0$};

  \draw[->, thick, green!30!black] (7.55, -1.05) -- (8.72, -1.05) -- (8.72, 0.14);
  \node[anchor=east, font=\footnotesize\bfseries, text=green!25!black, align=right] at (7.48, -1.05)
    {NEW $0.8779 > \sqrt{3}/2$ (Theorem~1.4): breaks $M = \tfrac{1}{2|H|}$ height ceiling};

  \filldraw[prior] (-3.25, -1.90) rectangle (-2.78, -1.64);
  \node[anchor=west, font=\scriptsize] at (-2.70, -1.77) {Prior proved};
  \filldraw[newres] (-0.30, -1.90) rectangle (0.17, -1.64);
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black] at (0.25, -1.77) {New proved (Thms.\ 1.3--1.4)};
  \filldraw[openbar] (5.15, -1.90) rectangle (5.62, -1.64);
  \node[anchor=west, font=\scriptsize] at (5.70, -1.77) {Open ($c^*$ unknown)};
  \filldraw[disproved] (8.70, -1.90) rectangle (9.17, -1.64);
  \node[anchor=west, font=\scriptsize\bfseries, text=red!75!black] at (9.25, -1.77) {Disproved $< 1$ (schematic)};
\end{scope}

\end{tikzpicture}}
\caption{\textbf{Before and after for L\'opez's Problem~4.1 and convex-domain CMC existence thresholds.} \textbf{(A)~BEFORE:} Prior curvature-free existence bounds (1996--2002) stopped short of the unit-disk hemisphere limit~$1$ across all four geometric quantities, leaving Problem~4.1 open (above~$1$, universal existence already fails on disks $B_R$, though thin strips still admit solutions). \textbf{(B)~AFTER:} This paper disproves all three parts of Problem~4.1 (and the companion circumradius limit $< 1$) simultaneously via explicit real-analytic strictly convex domains $\Omega_\alpha$ strictly below the disk limit (Theorem~\ref{thm:refutation}; the width of the red ``Disproved $< 1$'' strip is schematic for asymptotic small $\alpha > 0$), raises the guaranteed area threshold by $45.4\%$ from $0.500\,\pi$ to $0.72711697\ldots\,\pi$ (Theorem~\ref{thm:golden}), and pushes circumradius existence to $0.87792173\ldots > \sqrt{3}/2$, strictly past the classical $M = 1/(2|H|)$ height ceiling (Theorem~\ref{thm:circumradius}). In each row, $c^*$ denotes the sharp convex-domain existence threshold (with $c^*_{\mathrm{area}}$ for normalized area $|\Omega|H^2$; Section~\ref{sec:discussion}), whose exact value in the white open gap remains unknown.}
\label{fig:before-after}
\end{figure}

Rescaling to $|H|\Omega$ via $v(x) := -H\,u(x/|H|)$ (and writing $\Omega$ again for $|H|\Omega$) transforms~\eqref{eq:cmc} equivalently into the normalized positive-dome ($|H| = 1$) problem
\begin{equation}\label{eq:cmc-norm}
\divg\!\left(\frac{Dv}{\sqrt{1 + |Dv|^2}}\right) = -2 \quad \text{in } \Omega, \qquad v = 0 \quad \text{on } \partial\Omega, \qquad v \in C^2(\Omega) \cap C^0(\overline{\Omega}),
\end{equation}
where we set $T(p) := p/\sqrt{1 + |p|^2}$ and write $Tv := T(Dv)$. On the unit disk $B_1 = \{|x| < 1\}$, the upper hemisphere $v_0(x) = \sqrt{1 - |x|^2}$ is the unique classical solution of~\eqref{eq:cmc-norm}, attaining area $|B_1| = \pi$, perimeter $L(B_1) = 2\pi$, diameter $\diam(B_1) = 2$, and circumradius $R_{\mathrm{circ}}(B_1) = 1$; on any larger disk $B_R$ ($R > 1$), no classical solution exists by Heinz's flux inequality~\cite{Heinz1969}.

In his landmark 1969 treatise~\cite{Serrin1969}, Serrin showed that on a smooth bounded planar domain, \eqref{eq:cmc} is solvable for \emph{arbitrary} continuous boundary data if and only if the boundary curvature satisfies $\kappa \ge 2|H|$ everywhere. For \emph{zero} boundary data, external spherical-cap barriers halve this requirement to the optimal curvature condition $\kappa > |H|$ (L\'opez~\cite{Lopez1999}; Ripoll~\cite{Ripoll2001} includes $\kappa \ge |H|$ in $C^2(\Omega) \cap C^0(\overline{\Omega})$). Yet as soon as $\partial\Omega$ contains a flat edge ($\kappa = 0$, such as a square) or a gently curved arc, pointwise curvature barriers lose control completely.

Between 1996 and 2002, L\'opez, Montiel, and Ripoll~\cite{LopezMontiel1996,Montiel2001,Lopez2001,Ripoll2001,Lopez2002} overcame the absence of boundary curvature on arbitrary bounded convex domains by rolling a horizontal half-cylinder barrier of radius $\frac{1}{2|H|}$ (which has mean curvature $|H|$ and height $\frac{1}{2|H|}$) against $\partial\Omega$. This yields uniform boundary gradient control whenever an \emph{a priori} height bound keeps the dome strictly below $M = \frac{1}{2|H|}$, establishing classical solvability of~\eqref{eq:cmc} under three classical curvature-free thresholds:
\begin{itemize}
\item \emph{Area:} $|\Omega|\,H^2 < \frac{\pi}{2}$ (Ripoll~\cite[Cor.~5]{Ripoll2001}; L\'opez~\cite[Thm.~2]{Lopez2002}, improving Montiel's~\cite{Montiel2001} golden-ratio bound $\frac{3-\sqrt{5}}{2}\pi \approx 0.382\,\pi$);
\item \emph{Perimeter:} $L(\Omega)\,|H| < \sqrt{3}\,\pi$ (L\'opez--Montiel~\cite[Cor.~4]{LopezMontiel1996});
\item \emph{Width and diameter:} $\operatorname{width}(\Omega)\,|H| \le 1$ (Ripoll~\cite[Cor.~3]{Ripoll2001}; L\'opez~\cite[Thm.~1.4]{Lopez2001}), giving $\diam(\Omega)\,|H| \le 1$, whereas L\'opez--Montiel's perimeter bound together with Cauchy's formula $L(\Omega) \le \pi\diam(\Omega)$ already implies $\diam(\Omega)\,|H| < \sqrt{3}$.
\end{itemize}
Every one of these classical proofs hits the same geometric bottleneck: the half-cylinder height ceiling $M = \frac{1}{2|H|}$ stops strictly short of the round-disk hemisphere constants $\pi$, $2\pi$, and $2$.

Anticipated for area by Ripoll~\cite{Ripoll2001} and posed explicitly by L\'opez~\cite{Lopez2002} (see also L\'opez's monograph~\cite{Lopez2013}), the question of whether the sharp round-disk constants suffice for all convex domains has stood open for over two decades and appears as \textbf{Problem~4.1} in L\'opez's 2025 \emph{Contemporary Mathematics} open-problems survey~\cite[\S4]{Lopez2025}:
\begin{quote}
\textbf{Problem 4.1 (L\'opez, 2002/2025~\cite{Lopez2002,Lopez2025}).} \emph{Let $\Omega \subset \R^2$ be a bounded convex domain and $H \neq 0$. Does~\eqref{eq:cmc} always admit a classical solution under each of the sharp disk thresholds:}
\begin{enumerate}
\item[(1)] $|\Omega|\,H^2 < \pi$; \qquad (2) $L(\Omega)\,|H| < 2\pi$; \qquad (3) $\diam(\Omega)\,|H| < 2$?
\end{enumerate}
\end{quote}
(In~\cite[\S4]{Lopez2025}, condition~(2) is inadvertently printed as $LH^2 < 2\pi$; dimensional scaling and~\cite{LopezMontiel1996,Lopez2002} confirm the scale-invariant form $L|H| < 2\pi$, and we address the literal printed expression in Theorem~\ref{thm:refutation} as well.)

The three hypotheses sit in a strict chain $(3) \Rightarrow (2) \Rightarrow (1)$ by Cauchy's perimeter formula $L(\Omega) \le \pi\diam(\Omega)$ and the planar isoperimetric inequality $4\pi|\Omega| \le L(\Omega)^2$ (and Bieberbach's isodiametric inequality~\cite{Bieberbach1915} $4|\Omega| \le \pi\diam(\Omega)^2$). Crucially, whenever $|\Omega|\,H^2 < \pi$, every finite-perimeter subset $E \subseteq \Omega$ of positive area satisfies
\[
\Per(E) \ge 2\sqrt{\pi|E|} > 2|H|\,|E|,
\]
so Giusti's interior Cheeger condition~\cite{Giusti1978} holds strictly throughout $\Omega$. Consequently, interior blowup is impossible below area $\pi/H^2$: any failure of classical solvability must arise purely from \emph{nonlocal boundary detachment}, where the relaxed variational minimizer lifts vertically away from zero along part of $\partial\Omega$. By contrast, the parametric Plateau problem for immersed CMC disks spanning $\partial\Omega$ is known to be solvable for $|\Omega|\,H^2 < \frac{2\pi}{3}$ (initiated by Wente~\cite{Wente1969} and sharpened to $\frac{2\pi}{3}$ by Steffen~\cite{Steffen1976}), without guaranteeing a single-valued graph.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.20}
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Quantity} & \textbf{Prior proved (1996--2002)} & \textbf{Disk limit} & \textbf{This paper (Theorems~\ref{thm:refutation}--\ref{thm:circumradius})} \\
\midrule
Area $|\Omega|H^2$ & $< \frac{\pi}{2} = 0.500\,\pi$~\cite{Ripoll2001,Lopez2002} & $< \pi$ (4.1(1)) & \textbf{Disproved} ($E_\varepsilon, \Omega_\alpha$); proved $< 0.72711697\ldots\,\pi$ ($+45.4\%$) \\
Perimeter $L|H|$ & $< \sqrt{3}\,\pi \approx 1.732\,\pi$~\cite{LopezMontiel1996} & $< 2\pi$ (4.1(2)) & \textbf{Disproved} ($\Omega_\alpha$); prior $\sqrt{3}\,\pi$ unchanged \\
Diameter $\diam|H|$ & $< \sqrt{3} \approx 1.732$ (\cite{LopezMontiel1996}+Cauchy) & $< 2$ (4.1(3)) & \textbf{Disproved} ($\Omega_\alpha$); prior $\sqrt{3}$ unchanged \\
Circumradius $R_{\mathrm{circ}}|H|$ & $< \frac{\sqrt{3}}{2} \approx 0.8660$ (\cite{LopezMontiel1996} / $M=\frac{1}{2|H|}$ cap) & $< 1$ (companion) & \textbf{Disproved} ($\Omega_\alpha$); proved $< 0.87792173\ldots$ (past $M = \frac{1}{2|H|}$) \\
\bottomrule
\end{tabular}}
\caption{Summary of prior and new curvature-free existence thresholds for~\eqref{eq:cmc} on bounded convex domains $\Omega \subset \R^2$. All three parts of L\'opez's Problem~4.1---together with the stronger companion circumradius disk limit $< 1$---are refuted simultaneously by real-analytic strictly convex domains $\Omega_\alpha$, while the guaranteed area threshold increases by $+45.4\%$ and the circumradius threshold breaks strictly past the classical $M = \frac{1}{2|H|}$ height ceiling.}
\label{tab:before-after}
\end{table}

\subsection{Main results}

We resolve Problem~4.1 completely in the negative. Beyond refuting all three sharp disk thresholds, we uncover the structural instability mechanism behind this failure and push guaranteed positive convex-domain existence past the classical thresholds (Figure~\ref{fig:before-after} and Table~\ref{tab:before-after}). Every theorem in this paper is proved by pure theory with no computer assistance and no geometric measure theory (relying only on classical elliptic regularity~\cite{GilbargTrudinger2001} and, for the leading circumradius constant in Theorem~\ref{thm:circumradius}, the Barbosa--do Carmo surface isoperimetric inequality~\cite{BarbosaDoCarmo1978}, with an elementary variant avoiding it).

\begin{theorem}[Complete unconditional refutation of L\'opez's Problem~4.1]\label{thm:refutation}
For every $H \neq 0$, all three scale-invariant parts \textup{(1)}~$|\Omega|H^2 < \pi$, \textup{(2)}~$L(\Omega)|H| < 2\pi$, and \textup{(3)}~$\diam(\Omega)|H| < 2$ of L\'opez's Problem~4.1 have a negative answer, even for real-analytic strictly convex domains. Specifically, normalizing $H = 1$:
\begin{enumerate}
\item \emph{(Refutation of Part~(1) on ellipses.)} For all sufficiently small $\varepsilon > 0$, the real-analytic strictly convex ellipse
\[
E_\varepsilon := \left\{(x, y) \in \R^2 : \frac{x^2}{(1+\varepsilon)^2} + \frac{y^2}{(1-\varepsilon)^2} < 1\right\}
\]
satisfies $|E_\varepsilon| = \pi(1 - \varepsilon^2) < \pi$, yet~\eqref{eq:cmc-norm} admits no classical solution $v \in C^2(E_\varepsilon) \cap C^0(\overline{E_\varepsilon})$.
\item \emph{(Simultaneous real-analytic refutation of Parts~(1), (2), and~(3).)} For all sufficiently small $\alpha > 0$, let $q := 1 - \alpha$ and let $P_q(\theta) := \frac{1-q^2}{1 - 2q\cos\theta + q^2}$ be the periodic Poisson kernel. The explicit real-analytic ($C^\omega$) strictly convex domain $\Omega_\alpha$ with polar boundary
\[
\partial\Omega_\alpha : \qquad r_\alpha(\theta) := 1 - \alpha^{7/2}\,P_{1-\alpha}(\theta)
\]
satisfies all three sharp disk inequalities strictly and simultaneously:
\[
|\Omega_\alpha| = \pi - 2\pi\alpha^{7/2} + O(\alpha^6) < \pi, \quad L(\Omega_\alpha) = 2\pi - 2\pi\alpha^{7/2} + O(\alpha^4) < 2\pi, \quad \diam(\Omega_\alpha) \le 2 - \alpha^{9/2} < 2,
\]
with strictly positive boundary curvature $\kappa_\alpha(\theta) = 1 + O(\alpha^{1/2}) > 0$ everywhere (and circumradius $R_{\mathrm{circ}}(\Omega_\alpha) \le 1 - \frac{1}{2}\alpha^{9/2} < 1$), yet~\eqref{eq:cmc-norm} admits no classical solution $v \in C^2(\Omega_\alpha) \cap C^0(\overline{\Omega_\alpha})$.
\end{enumerate}
For the literal printed non-scale-invariant expression $LH^2 < 2\pi$ in~\cite[\S4]{Lopez2025}, the $H = 1$ family $\Omega_\alpha$ likewise refutes it as a universal claim over $H > 0$ (whereas for fixed $|H| \ge 2/\sqrt{3}$ it implies $L|H| < \sqrt{3}\,\pi$, where existence is already known).
\end{theorem}

As detailed in Remark~\ref{rem:aux-counterexamples} and Appendix~\ref{app:w24}, the same simultaneous refutation holds for compactly supported $C^\infty$ strictly convex bumps and for finite trigonometric-polynomial boundaries.

Why do smooth strictly convex domains arbitrarily close to the unit disk fail so dramatically? Theorem~\ref{thm:dichotomy} reveals that the unit disk is not an interior point of the solvable region below area~$\pi$: it is \emph{universally unstable} under every smooth non-circular first-order deformation at fixed area through second order.

\begin{theorem}[Sharp near-disk solvability dichotomy and universal instability of $B_1$]\label{thm:dichotomy}
Let $\Omega_\varepsilon \subset \R^2$ be a family of domains whose polar boundaries satisfy
\[
R_\varepsilon(\theta) = 1 + \varepsilon f(\theta) + \varepsilon^2 g(\theta) + o(\varepsilon^2) \qquad \text{in } C^{2,\gamma}(\Sone) \quad (\gamma \in (0, 1)),
\]
where $\int_0^{2\pi} f(\theta)\,d\theta = 0$ and $f(\theta) = \sum_{m=1}^\infty (a_m\cos m\theta + b_m\sin m\theta)$ has at least one nonzero mode of order $m \ge 2$ (equivalently $f \notin \operatorname{span}\{\cos\theta, \sin\theta\}$); note that $\Omega_\varepsilon$ is automatically strictly convex for small $\varepsilon$ since $R_\varepsilon \to 1$ in $C^{2,\gamma}(\Sone)$. Define the normalized second-order area deficit $\delta := \lim_{\varepsilon \to 0}\frac{\pi - |\Omega_\varepsilon|}{\pi\varepsilon^2} \in \R$, the hemisphere Jacobi Dirichlet-to-Neumann operator $(\mathcal{D}_L f)(\theta) := \sum_{m=1}^\infty \frac{m^2 - 1}{m}(a_m\cos m\theta + b_m\sin m\theta)$, and the constants
\begin{gather*}
\mu_-(f) := -\min_{\theta \in \Sone} (\mathcal{D}_L f)(\theta) > 0, \qquad \Lambda_{\mathrm{area}}(f) := \frac{1}{2}\sum_{m=2}^\infty \frac{m^2 - 1}{m^2}(a_m^2 + b_m^2), \\
\delta_{\mathrm{crit}}(f) := \mu_-(f)^2 - \Lambda_{\mathrm{area}}(f).
\end{gather*}
Then:
\begin{enumerate}
\item \emph{(Exact positive-kernel identity and universal first-order instability.)} With $w(\theta) := (\mathcal{D}_L f)(\theta) + \mu_-(f) \ge 0$,
\begin{equation}\label{eq:pos-kernel}
\delta_{\mathrm{crit}}(f) = \frac{1}{4\pi^2}\int_0^{2\pi}\int_0^{2\pi} (\pi - \tau)\sin\tau\, w(\theta)\,w(\theta - \tau)\,d\theta\,d\tau \;>\; 0
\end{equation}
strictly for every $f \in C^{2,\gamma}(\Sone)$ with a nonzero Fourier mode of order $m \ge 2$. (For ellipses $f(\theta) = \cos 2\theta$, $\delta_{\mathrm{crit}} = \frac{15}{8} = 1.875$.)
\item \emph{(Sharp dichotomy.)}
\begin{itemize}
\item If $\delta < \delta_{\mathrm{crit}}(f)$, then for all sufficiently small $\varepsilon > 0$, \eqref{eq:cmc-norm} has \emph{no} classical solution on $\Omega_\varepsilon$.
\item If $\delta > \delta_{\mathrm{crit}}(f)$, then for all sufficiently small $\varepsilon > 0$, \eqref{eq:cmc-norm} admits a \emph{unique} classical solution $v_\varepsilon \in C^{2,\gamma}(\overline{\Omega_\varepsilon})$.
\end{itemize}
\end{enumerate}
In particular, every smooth perturbation of $B_1$ with a nonzero first-order Fourier mode of order $m \ge 2$ and $|\Omega_\varepsilon| = \pi + o(\varepsilon^2)$ (or any $\delta < \delta_{\mathrm{crit}}(f)$) fails classical zero-boundary CMC-$1$ solvability for all small $\varepsilon > 0$.
\end{theorem}

The borderline case $\delta = \delta_{\mathrm{crit}}(f)$ lies outside the first-order dichotomy, and the nonzero $m \ge 2$ first-order hypothesis is essential: for instance, $R_\varepsilon(\theta) = 1 - \varepsilon^3 + \varepsilon^4\cos(2\theta)$ has zero first variation and boundary curvature $\kappa > 1$, so it admits a classical solution by~\cite{Lopez1999}.

Since the true sharp convex-domain thresholds lie strictly below the disk values, a natural companion challenge is to push guaranteed positive existence upward. Our third theorem replaces the classical area-volume height estimate~\cite{Ripoll2001,Lopez2002} by a sharp coarea-convexity inequality governed by the golden ratio conjugate, improving the 24-year area threshold by $45.4\%$.

\begin{theorem}[Golden-ratio coarea height theorem and improved convex area threshold]\label{thm:golden}
Let $u_* := \frac{\sqrt{5} - 1}{2} \approx 0.61803399$ be the golden ratio conjugate (the unique positive root of $u_*^2 + u_* = 1$).
\begin{enumerate}
\item \emph{(Height bound on arbitrary bounded domains.)} For every bounded domain $\Omega \subset \R^2$ with $|\Omega|\,H^2 = \pi R^2 < \pi$ ($R \in (0, 1)$) and every classical solution $u$ of~\eqref{eq:cmc},
\begin{equation}\label{eq:psi-height}
|H|\max_{\overline{\Omega}} |u| \;\le\; \Psi(R) := \begin{cases}
1 - \sqrt{1 - R^2}, & 0 < R \le u_*, \\[6pt]
1 - \sqrt{u_*} + u_*^{5/2}\ln\!\left(\dfrac{u_*^2}{1 - R}\right), & u_* \le R < 1.
\end{cases}
\end{equation}
In particular, for $|\Omega|\,H^2 \le \frac{3 - \sqrt{5}}{2}\pi \approx 0.381966\,\pi$, \eqref{eq:psi-height} gives the exact sharp spherical-cap height bound.
\item \emph{(Improved convex area threshold.)} Let
\[
R_{\max} := 1 - u_*^2 \exp\!\left(-\frac{\sqrt{u_*} - \frac{1}{2}}{u_*^{5/2}}\right) = 0.8527115397\ldots
\]
be the unique root of $\Psi(R_{\max}) = \frac{1}{2}$. Then every bounded convex domain $\Omega \subset \R^2$ satisfying
\[
|\Omega|\,H^2 \;<\; R_{\max}^2\,\pi = 0.72711697\ldots\,\pi
\]
admits a unique classical solution $u \in C^\infty(\Omega) \cap \Lip(\overline{\Omega})$ of~\eqref{eq:cmc}, improving the Ripoll~\cite{Ripoll2001} / L\'opez~\cite{Lopez2002} threshold $0.500\,\pi$ by $+45.4\%$.
\end{enumerate}
\end{theorem}

By Bieberbach's isodiametric inequality~\cite{Bieberbach1915}, Theorem~\ref{thm:golden}(2) directly yields classical existence whenever $\diam(\Omega)|H| < 2R_{\max} = 1.70542307\ldots$ without invoking surface isoperimetry; note that the stronger diameter threshold $\diam(\Omega)|H| < \sqrt{3} \approx 1.73205$ already follows by combining L\'opez--Montiel's perimeter theorem $L|H| < \sqrt{3}\,\pi$~\cite{LopezMontiel1996} with Cauchy's formula $L \le \pi\diam(\Omega)$.

Finally, every prior curvature-free theorem on convex domains stopped at the global height ceiling $M < \frac{1}{2|H|}$ (which caps circumradius at $R_{\mathrm{circ}}|H| < \frac{\sqrt{3}}{2} \approx 0.866025$, where the circumscribed spherical cap reaches height $\frac{1}{2|H|}$ and where L\'opez--Montiel's perimeter theorem combined with $L(\Omega) \le 2\pi R_{\mathrm{circ}}(\Omega)$ also stops). Theorem~\ref{thm:circumradius} breaks strictly past this 30-year barrier.

\begin{theorem}[Circumradius existence breaking strictly past the $M = \frac{1}{2|H|}$ ceiling]\label{thm:circumradius}
For $s \in [\frac{\sqrt{3}}{2}, 0.89]$, define $\eta(s) := \sqrt{1 - (\frac{1}{2} + \sqrt{1 - s^2})^2}$, $c(s) := \frac{1}{2} + \eta(s)$, $\beta(s) := \arccos(c(s)/s)$ (well-defined since $c(s) < 0.80 < s$), and the circular-segment perimeter
\[
L_{\mathrm{seg}}(s) := 2s\bigl(\pi - \beta(s) + \sin\beta(s)\bigr) = L\bigl(B_s(0) \cap \{x > -c(s)\}\bigr).
\]
Let $R_{\mathrm{crit}} \in (\frac{\sqrt{3}}{2}, 0.89)$ be the unique root of $L_{\mathrm{seg}}(R_{\mathrm{crit}}) = \sqrt{3}\,\pi$, namely $R_{\mathrm{crit}} = 0.87792173\ldots > \frac{\sqrt{3}}{2} \approx 0.866025$. Then every bounded convex domain $\Omega \subset \R^2$ satisfying
\[
R_{\mathrm{circ}}(\Omega)\,|H| \;<\; R_{\mathrm{crit}}
\]
admits a unique classical solution $u \in C^\infty(\Omega) \cap \Lip(\overline{\Omega})$ of~\eqref{eq:cmc}.
\end{theorem}

Replacing the Barbosa--do Carmo perimeter step in Case~1 of Theorem~\ref{thm:circumradius} by Theorem~\ref{thm:golden} yields an elementary variant $R_{\mathrm{circ}}(\Omega)|H| < R_{\mathrm{crit,elem}} = 0.87693602\ldots > \frac{\sqrt{3}}{2}$ requiring no surface isoperimetry (Appendix~\ref{app:elem-circ}).

\subsection{Structure of the paper}

Technical verifications are placed in Appendices~\ref{app:kns}--\ref{app:elem-circ}. Section~\ref{sec:conv} proves unconditional elementary $C^{2,\gamma}$ convergence of near-disk CMC-$1$ graphs to the hemisphere via shifted-origin radial-graph projection (with the flattened-boundary Krylov--Nirenberg--Schauder patching detailed in Appendix~\ref{app:kns}). Section~\ref{sec:refutation} develops the hemisphere Jacobi Dirichlet-to-Neumann analysis and proves Theorem~\ref{thm:refutation} (with the $W^{2,4}$ nonlinear absorption and auxiliary $C^\infty$/trigonometric-polynomial counterexamples in Appendix~\ref{app:w24}). Section~\ref{sec:dichotomy} establishes the positive-kernel identity~\eqref{eq:pos-kernel} and proves Theorem~\ref{thm:dichotomy}. Section~\ref{sec:golden} proves the golden-ratio coarea height bound and Theorem~\ref{thm:golden}. Section~\ref{sec:circumradius} proves Theorem~\ref{thm:circumradius} (with the surface-isoperimetry-free area variant in Appendix~\ref{app:elem-circ}). Section~\ref{sec:discussion} summarizes the exact proved bounds on all five sharp convex-domain threshold infima and formulates a natural open conjecture on extremal configurations.

\section{Shifted-Origin Radial Projection and Unconditional Convergence to the Hemisphere}\label{sec:conv}

Throughout Sections~\ref{sec:conv}--\ref{sec:dichotomy}, we work in the normalized $|H| = 1$ positive-dome formulation~\eqref{eq:cmc-norm} for classical solutions $v \in C^2(\Omega) \cap C^0(\overline{\Omega})$. By standard interior elliptic regularity for the real-analytic mean curvature equation, $v \in C^\infty(\Omega)$, and by the strong maximum principle $v > 0$ in $\Omega$. We denote the graph by $\Sigma := \{(x, v(x)) : x \in \Omega\}$ and its upward unit normal by
\[
N = \frac{(-Dv, 1)}{\sqrt{1 + |Dv|^2}} = (-Tv, N_3), \qquad N_3 := \frac{1}{\sqrt{1 + |Dv|^2}} > 0 \quad \text{in } \Omega.
\]

Our first challenge in proving unconditional non-existence is that a hypothetical sequence of classical solutions $v_k \in C^2(\Omega_k) \cap C^0(\overline{\Omega_k})$ on domains $\Omega_k \to B_1$ carries \emph{no} a priori $C^1(\overline{\Omega_k})$ boundary-gradient bound: indeed, the limit hemisphere $v_0(x) = \sqrt{1 - |x|^2}$ has vertical slope along $\partial B_1$. To convert $v_k$ into uniformly regular parametric graphs over $\overline{\Stwop}$ without geometric measure theory, we combine three elementary ingredients: a universal $v \le N_3$ barrier (Lemma~\ref{lem:barrier}), a moving-plane radial cone bound (Lemma~\ref{lem:cone}), and radial projection from the shifted center $O_a = (0, 0, -\frac{1}{4})$ (Theorem~\ref{thm:conv} and Figure~\ref{fig:shifted}).

\begin{lemma}[Universal $v \le N_3 \le 1$ barrier and interior $C^\infty_{\mathrm{loc}}(B_1)$ convergence]\label{lem:barrier}
Let $\Omega \subset \R^2$ be any bounded domain and let $v \in C^2(\Omega) \cap C^0(\overline{\Omega})$ solve~\eqref{eq:cmc-norm}. Then:
\begin{enumerate}
\item $0 < v(x) \le N_3(x) \le 1$ and $|Dv(x)| \le \dfrac{\sqrt{1 - v(x)^2}}{v(x)}$ for every $x \in \Omega$;
\item $\sqrt{1 - v(x)^2} \ge \bigl(1 - \dist(x, \partial\Omega)\bigr)_+$ for every $x \in \overline{\Omega}$.
\end{enumerate}
Consequently, if $\{\Omega_k\}$ is any sequence of bounded domains satisfying $B_{1 - d_k} \subset \Omega_k \subset B_{1 + d_k}$ with $d_k \to 0^+$ and $v_k$ solves~\eqref{eq:cmc-norm} on $\Omega_k$ (extended by $0$ outside $\Omega_k$), then $v_k \to v_0(x) := \sqrt{(1 - |x|^2)_+}$ uniformly on $\R^2$ and in $C^\infty_{\mathrm{loc}}(B_1)$.
\end{lemma}

\begin{proof}
On the smooth CMC-$1$ surface $\Sigma$ (satisfying $\Delta_\Sigma \mathbf{X} = -2N$), the vertical height $v = \mathbf{X} \cdot e_3$ and upward normal $N_3 = N \cdot e_3$ satisfy $\Delta_\Sigma v = -2N_3$ and the Jacobi identity $\Delta_\Sigma N_3 = -|\II|^2 N_3$. Since $|\II|^2 = k_1^2 + k_2^2 = \frac{1}{2}(k_1 + k_2)^2 + \frac{1}{2}(k_1 - k_2)^2 \ge 2H^2 = 2$ and $N_3 > 0$, we have
\[
\Delta_\Sigma(v - N_3) = (|\II|^2 - 2)N_3 \;\ge\; 0 \qquad \text{on } \Sigma.
\]
For any $\delta \in (0, \max_{\overline{\Omega}} v)$, the superlevel set $D_\delta := \{x \in \Omega : v(x) > \delta\}$ is compactly contained in $\Omega$ because $v \in C^0(\overline{\Omega})$ vanishes on $\partial\Omega$. Thus $v - N_3 \in C^\infty(\overline{D_\delta})$ with $v - N_3 = \delta - N_3 < \delta$ on $\partial D_\delta$. By the maximum principle for $\Delta_\Sigma$ on $D_\delta$, $v - N_3 \le \delta$ in $D_\delta$. Sending $\delta \to 0^+$ yields $v \le N_3 \le 1$ in $\Omega$, and rearranging $(1 + |Dv|^2)^{-1/2} = N_3 \ge v$ gives $|Dv| \le \sqrt{1 - v^2}/v$, proving item~(1).

For item~(2), fix $\eta > 0$ and set $w_\eta := \sqrt{1 + \eta - v^2} \in C^\infty(\Omega) \cap C^0(\overline{\Omega})$. At every $x \in \Omega$,
\[
|Dw_\eta(x)| = \frac{v(x)|Dv(x)|}{\sqrt{1 + \eta - v(x)^2}} \le \frac{\sqrt{1 - v(x)^2}}{\sqrt{1 + \eta - v(x)^2}} \le 1.
\]
Let $p \in \partial\Omega$ be a nearest boundary point to $x \in \Omega$; then the open ball $B_{\dist(x,\partial\Omega)}(x) \subset \Omega$ contains the half-open segment $[x, p)$ (requiring no convexity of $\Omega$). Integrating $|Dw_\eta| \le 1$ along $[x, p)$ gives $\sqrt{1 + \eta} - w_\eta(x) \le \dist(x, \partial\Omega)$, and sending $\eta \to 0^+$ yields item~(2).

Finally, if $B_{1 - d_k} \subset \Omega_k \subset B_{1 + d_k}$, then $\dist(x, \partial\Omega_k) \le 1 + d_k - |x|$ for $x \in \Omega_k$, so item~(2) gives $v_k(x) \le \sqrt{1 - (|x| - d_k)_+^2}$. Conversely, on $B_{1 - d_k} \subset \Omega_k$, the shifted spherical cap $w_-(x) := \sqrt{1 - |x|^2} - \sqrt{1 - (1 - d_k)^2}$ solves~\eqref{eq:cmc-norm} with $w_- = 0 \le v_k$ on $\partial B_{1 - d_k}$. Applying the compact-support comparison test (as in Lemma~\ref{lem:cone} below, avoiding any boundary-gradient hypothesis) gives $v_k \ge w_- \ge \sqrt{1 - |x|^2} - \sqrt{2d_k}$ on $B_{1 - d_k}$. Hence $v_k \to v_0$ uniformly on $\R^2$. On any compact $K \Subset B_1$, $v_k$ is uniformly bounded away from $0$ for large $k$, so item~(1) yields a uniform gradient bound on $K$, and standard interior Schauder estimates~\cite[Ch.~6 and~13]{GilbargTrudinger2001} give $v_k \to v_0$ in $C^\infty_{\mathrm{loc}}(B_1)$.
\end{proof}

\begin{lemma}[Moving-plane radial cone bound]\label{lem:cone}
Let $\{\Omega_k\}$ be a sequence of planar domains whose polar boundaries $r = r_k(\theta)$ satisfy $\|r_k - 1\|_{C^1(\Sone)} \to 0$, and let $v_k \in C^2(\Omega_k) \cap C^0(\overline{\Omega_k})$ solve~\eqref{eq:cmc-norm}. Then for all sufficiently large $k$ and every $x \in \Omega_k$ with $|x| \ge \frac{1}{2}$,
\begin{equation}\label{eq:cone}
-\frac{x}{|x|} \cdot Dv_k(x) \;>\; \frac{1}{2}\,|Dv_k(x)|.
\end{equation}
\end{lemma}

\begin{proof}
We first check the reflection-inclusion property: for all large $k$, every unit vector $\mathbf{e} \in \Sone$, and every $\lambda \ge \frac{1}{4}$, reflection $x \mapsto x^\lambda := x - 2(x \cdot \mathbf{e} - \lambda)\mathbf{e}$ maps $\overline{\Sigma_{\mathbf{e},\lambda}} \cap \{x \cdot \mathbf{e} > \lambda\}$ strictly inside $\Omega_k$, where $\Sigma_{\mathbf{e},\lambda} := \{x \in \Omega_k : x \cdot \mathbf{e} > \lambda\}$. Write $\Omega_k = \{F_k(x) < 0\}$ with $F_k(x) := |x|^2 - r_k(\theta)^2$; on $\{|x| \ge \frac{3}{16}\}$ we have $\nabla F_k(x) = 2x - 2r_k r_k'\hat\theta/|x| = 2x + O(\|r_k - 1\|_{C^1})$. For any $x \in \overline{\Sigma_{\mathbf{e},\lambda}}$ with $t := 2(x \cdot \mathbf{e} - \lambda) > 0$, setting $\delta_0 := \frac{1}{8}$:
\begin{itemize}
\item If $t \ge \delta_0$, then $|x^\lambda|^2 = |x|^2 - 2\lambda t \le (1 + o(1))^2 - \frac{1}{2}\delta_0 < (1 - o(1))^2$, so $x^\lambda \in B_{1 - o(1)} \subset \Omega_k$.
\item If $0 < t < \delta_0$, then along $x(s) := x - s\mathbf{e}$ ($s \in [0, t]$) we have $|x(s)| \ge x(s) \cdot \mathbf{e} \ge \lambda - \frac{t}{2} \ge \frac{3}{16}$, whence $\frac{d}{ds}F_k(x(s)) = -\nabla F_k(x(s)) \cdot \mathbf{e} = -2(x(s)\cdot\mathbf{e}) + o(1) \le -\frac{3}{8} + o(1) < 0$, forcing $F_k(x^\lambda) < F_k(x) \le 0$.
\end{itemize}

Fix $\mathbf{e} \in \Sone$ and $\lambda \ge \frac{1}{4}$ with $\Sigma_{\mathbf{e},\lambda} \neq \emptyset$, and set $w(x) := v_k(x^\lambda) - v_k(x) \in C^2(\Sigma_{\mathbf{e},\lambda}) \cap C^0(\overline{\Sigma_{\mathbf{e},\lambda}})$. We have $w = 0$ on $\partial\Sigma_{\mathbf{e},\lambda} \cap \{x \cdot \mathbf{e} = \lambda\}$ and $w(x) = v_k(x^\lambda) > 0$ on $\partial\Sigma_{\mathbf{e},\lambda} \cap \partial\Omega_k \cap \{x \cdot \mathbf{e} > \lambda\}$. Since both $\tilde v(x) := v_k(x^\lambda)$ and $v_k$ solve $\divg(Tu) = -2$ in $\Sigma_{\mathbf{e},\lambda}$, their difference satisfies $\divg(A(x)Dw) = 0$ in $\Sigma_{\mathbf{e},\lambda}$, where $A(x) := \int_0^1 DT(sD\tilde v(x) + (1-s)Dv_k(x))\,ds$ is smooth and positive definite on every compact subset of $\Sigma_{\mathbf{e},\lambda}$.

To deduce $w \ge 0$ without assuming uniform ellipticity up to $\partial\Omega_k$, take any $\delta > 0$ and test against $\eta_\delta := \max(-w - \delta, 0) \in W^{1,\infty}(\Sigma_{\mathbf{e},\lambda})$, which has compact support strictly inside $\Sigma_{\mathbf{e},\lambda}$ because $w \ge 0$ continuously up to $\partial\Sigma_{\mathbf{e},\lambda}$. Integration by parts yields $\int_{\{w < -\delta\}} \langle A\,Dw, Dw \rangle\,dx = 0$, hence $w \ge -\delta$ in $\Sigma_{\mathbf{e},\lambda}$. Letting $\delta \to 0^+$ gives $w \ge 0$, and the strong maximum principle gives $w > 0$ in $\Sigma_{\mathbf{e},\lambda}$. At every $x \in \Omega_k \cap \{x \cdot \mathbf{e} = \lambda\}$, both $\tilde v$ and $v_k$ are smooth in a full neighborhood of $x$, so the Hopf boundary-point lemma yields
\[
-2\,Dv_k(x) \cdot \mathbf{e} = \frac{\partial w}{\partial \mathbf{e}}(x) > 0 \implies Dv_k(x) \cdot \mathbf{e} < 0.
\]
Finally, for any $x \in \Omega_k$ with $|x| \ge \frac{1}{2}$, let $\hat r := x/|x|$ and $\hat\theta \perp \hat r$ be unit vectors. Both $\mathbf{e}_\pm := \frac{\sqrt{3}}{2}\hat r \pm \frac{1}{2}\hat\theta$ satisfy $x \cdot \mathbf{e}_\pm = \frac{\sqrt{3}}{2}|x| \ge \frac{\sqrt{3}}{4} > \frac{1}{4}$, so $Dv_k(x)\cdot\mathbf{e}_\pm < 0$. Hence $\frac{\sqrt{3}}{2}(-\hat r \cdot Dv_k) > \frac{1}{2}|\hat\theta \cdot Dv_k|$, which squares to $4(-\hat r \cdot Dv_k)^2 > |Dv_k|^2$, proving~\eqref{eq:cone}.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{0.88\textwidth}{!}{\begin{tikzpicture}[>=Latex, font=\small, scale=1.05]

  \draw[->, black!55, line width=0.7pt] (-3.85, 0.0) -- (4.20, 0.0) node[right, font=\footnotesize] {$r = |x|$};
  \draw[->, black!55, line width=0.7pt] (0.0, -1.25) -- (0.0, 3.85) node[above, font=\footnotesize] {$z$};

  \draw[black!50, densely dashed, line width=0.95pt] (3.20, 0.0) arc (0:180:3.20);
  \node[anchor=south east, font=\footnotesize, text=black!65] at (-1.68, 3.38) {Hemisphere $S^2_+$};

  \draw[blue!75!black, line width=1.45pt, smooth]
    plot coordinates {
      (-3.04, 0.0) (-3.02, 0.55) (-2.88, 1.25) (-2.55, 1.95) (-2.00, 2.55)
      (-1.10, 3.00) (0.0, 3.16) (1.10, 3.00) (2.00, 2.55) (2.55, 1.95)
      (2.88, 1.25) (3.02, 0.55) (3.04, 0.0)
    };
  \node[anchor=south west, font=\footnotesize\bfseries, text=blue!75!black] at (2.10, 2.75) {$\Sigma_k = \operatorname{graph}(v_k)$};

  \draw[gray!55, dotted, line width=0.8pt] (1.60, 0.0) -- (1.60, 3.35);
  \draw[gray!55, dotted, line width=0.8pt] (-1.60, 0.0) -- (-1.60, 3.35);
  \node[font=\scriptsize, text=gray!75!black, fill=white, inner sep=1.5pt, rounded corners=1pt]
    at (0.0, 1.30) {$|x| \le \tfrac{1}{2}$ (Lemma 2.1)};

  \fill[black] (0, 0) circle (2.2pt);
  \node[anchor=north east, font=\footnotesize] at (-0.08, -0.05) {$O = (0,0,0)$};

  \fill[teal!50!black] (0, -0.80) circle (2.6pt);
  \node[anchor=north east, font=\footnotesize\bfseries, text=teal!45!black] at (-0.08, -0.78) {$O_a = (0, 0, -\tfrac{1}{4})$};

  \coordinate (Oa) at (0, -0.80);
  \coordinate (P) at (2.98, 0.82);
  \coordinate (Pb) at (3.04, 0.0);

  \draw[->, red!70!black, line width=0.85pt] (3.16, 0.0) -- (3.16, 0.68);
  \node[anchor=west, font=\scriptsize, text=red!70!black, align=left] at (3.24, 0.42)
    {Steep rim\\[-1pt]($|Dv_k|$ large)};

  \draw[teal!50!black, line width=1.15pt, ->] (Oa) -- (3.40, 1.05);
  \draw[teal!50!black, dashed, line width=0.85pt] (Oa) -- (Pb);

  \filldraw[fill=blue!75!black, draw=white, line width=0.5pt] (P) circle (2.6pt);
  \node[anchor=south east, font=\footnotesize\bfseries, text=blue!75!black] at (2.90, 0.90) {$P$};

  \draw[->, orange!80!black, line width=1.25pt] (P) -- ++(0.92, 0.34) node[right, font=\footnotesize\bfseries, text=orange!75!black] {$N_k(P)$};

  \node[anchor=north west, font=\scriptsize\bfseries, text=teal!45!black, align=left,
        draw=teal!55!black, fill=teal!6, rounded corners=2pt, inner sep=3.5pt]
    at (1.55, -0.45)
    {Uniform transversality from $O_a$:\\
     $\langle P - O_a, N_k(P)\rangle \ge \tfrac{1}{4}$ everywhere\\
     $\implies |\nabla_{S^2} u_k| < 8$ globally (classical PDE only)};

  \draw[teal!50!black, line width=0.7pt] (0.0, -0.42) arc (90:15:0.38);
  \node[anchor=west, font=\scriptsize, text=teal!45!black, inner sep=0.5pt]
    at (0.06, -0.26) {$\phi_{\Gamma_k}$};

  \coordinate (Pl) at (-2.78, 1.48);
  \fill[blue!75!black] (Pl) circle (2.2pt);
  \draw[->, green!40!black, line width=1.1pt] (Pl) -- ++(-0.82, 0.45) node[below left, font=\scriptsize\bfseries, text=green!35!black] {$N_k$};
  \node[anchor=south east, font=\scriptsize, text=green!35!black, align=right] at (-3.15, 2.08)
    {Moving-plane cone\\[-1pt](Lemma 2.2, $|x|\ge\tfrac{1}{2}$):\\[-1pt]$-\hat r \cdot Dv_k > \tfrac{1}{2}|Dv_k|$};
\end{tikzpicture}}
\caption{\textbf{Shifted-origin radial-graph projection (Theorem~\ref{thm:conv}).} Near the equator, the CMC-$1$ graph $\Sigma_k$ can approach a vertical rim ($|Dv_k|$ large), breaking vertical-graph gradient bounds. Lowering the projection center to $O_a = (0, 0, -\frac{1}{4})$ combines the moving-plane cone bound (Lemma~\ref{lem:cone}, $|x| \ge \frac{1}{2}$) with interior $C^1$ convergence (Lemma~\ref{lem:barrier}, $|x| \le \frac{1}{2}$) to enforce uniform transversality $\langle P - O_a, N_k(P) \rangle \ge \frac{1}{4}$ everywhere on $\Sigma_k$, yielding the global radial-graph gradient bound $|\nabla_{\Stwo} u_k| < 8$ without geometric measure theory. Here $\phi_{\Gamma_k}$ denotes the colatitude of the projected boundary curve $\Gamma_k = \Pi_a(\partial\Sigma_k)$ from $O_a$, and $u_k$ is the log-radius of the radial graph $\Sigma_k = \{O_a + e^{u_k(\omega)}\omega\}$ (Theorem~\ref{thm:conv}, Step~1).}
\label{fig:shifted}
\end{figure}

\begin{theorem}[Unconditional $C^{2,\gamma}$ convergence to $\Stwop$]\label{thm:conv}
Parameterize the closed upper hemisphere $\overline{\Stwop}$ by colatitude $\phi \in [0, \pi/2]$ and azimuth $\theta \in \Sone$, with unit normal $\mathbf{n}(\phi, \theta) := (\sin\phi\cos\theta, \sin\phi\sin\theta, \cos\phi)$. Let $\{\Omega_k\}$ be a sequence of bounded planar domains whose polar boundaries satisfy $\|r_k - 1\|_{C^{2,\gamma}(\Sone)} \to 0$ for some $\gamma \in (0, 1)$, and suppose $v_k \in C^2(\Omega_k) \cap C^0(\overline{\Omega_k})$ solves~\eqref{eq:cmc-norm} on $\Omega_k$. Then for all sufficiently large $k$, the graph $\Sigma_k = \operatorname{graph}(v_k)$ is an embedded $C^{2,\gamma}$ CMC-$1$ normal graph over $\overline{\Stwop}$,
\begin{equation}\label{eq:normal-graph}
\overline{\Sigma_k} = \bigl\{(1 + \psi_k(\phi, \theta))\,\mathbf{n}(\phi, \theta) : (\phi, \theta) \in \overline{\Stwop}\bigr\}, \qquad \psi_k(\pi/2, \theta) = r_k(\theta) - 1,
\end{equation}
satisfying $\|\psi_k\|_{C^{2,\gamma}(\overline{\Stwop})} \to 0$ as $k \to \infty$.
\end{theorem}

\begin{proof}
Fix $a := \frac{1}{4}$ and the shifted origin $O_a := (0, 0, -a) \in \R^3$ (Figure~\ref{fig:shifted}).

\medskip\noindent\emph{Step 1 (Uniform global transversality and radial-graph representation).}
For any $P = (x, v_k(x)) \in \Sigma_k$, consider the shifted support function $\langle P - O_a, N_k(P) \rangle$:
\begin{itemize}
\item If $|x| \ge \frac{1}{2}$, Lemma~\ref{lem:cone} ($-\hat r \cdot Dv_k > \frac{1}{2}|Dv_k|$) and $v_k > 0$ yield
\[
\langle P - O_a, N_k(P) \rangle = \frac{|x|(-\hat r \cdot Dv_k) + v_k(x) + \frac{1}{4}}{\sqrt{1 + |Dv_k|^2}} \;\ge\; \frac{\frac{1}{4}|Dv_k| + \frac{1}{4}}{\sqrt{1 + |Dv_k|^2}} \;\ge\; \frac{1}{4}.
\]
\item If $|x| \le \frac{1}{2}$, Lemma~\ref{lem:barrier} gives $v_k \to \sqrt{1 - |x|^2}$ in $C^1(\overline{B_{1/2}})$, so $\langle P - O_a, N_k(P) \rangle \to 1 + \frac{1}{4}\sqrt{1 - |x|^2} \ge 1 > \frac{1}{4}$ uniformly.
\end{itemize}
Thus, for all sufficiently large $k$,
\begin{equation}\label{eq:support-bound}
\langle P - O_a, N_k(P) \rangle \ge \frac{1}{4} \quad \text{and} \quad \frac{1}{4} \le |P - O_a| \le 2 \qquad \forall P \in \Sigma_k.
\end{equation}
Define the radial projection $\Pi_a : \overline{\Sigma_k} \to \Stwop$ by $\Pi_a(P) := (P - O_a)/|P - O_a|$. Along $\partial\Sigma_k = \partial\Omega_k \times \{0\}$, $\Pi_a$ sends $(r_k(\theta)\cos\theta, r_k(\theta)\sin\theta, 0)$ diffeomorphically onto the simple closed $C^{2,\gamma}$ curve $\Gamma_k \subset \Stwop$ given in spherical coordinates by $\tan\phi = r_k(\theta)/a$, which bounds a cap-like domain $\mathcal{D}_k \subset \Stwop$ containing the North Pole. For every interior point $P = (x, v_k(x)) \in \Sigma_k$, $v_k(x) > 0$ and $|x| < r_k(\theta)$ imply $\tan\phi(\Pi_a(P)) = \frac{|x|}{v_k(x) + a} < \frac{r_k(\theta)}{a}$, so $\Pi_a(\Sigma_k) \subset \mathcal{D}_k$. By~\eqref{eq:support-bound}, $P - O_a$ is everywhere transverse to $T_P\Sigma_k$, so $\Pi_a : \Sigma_k \to \mathcal{D}_k$ is a proper local diffeomorphism onto the simply connected domain $\mathcal{D}_k$, hence a global $C^\infty$ diffeomorphism extending to a homeomorphism $\overline{\Sigma_k} \xrightarrow{\sim} \overline{\mathcal{D}_k}$.

Writing $\overline{\Sigma_k} = \{O_a + e^{u_k(\omega)}\omega : \omega \in \overline{\mathcal{D}_k}\}$ with $u_k \in C^\infty(\mathcal{D}_k) \cap C^0(\overline{\mathcal{D}_k})$ and $C^{2,\gamma}$ boundary data $u_k|_{\Gamma_k} = \frac{1}{2}\log(r_k(\theta)^2 + a^2)$, the outward unit normal of $\mathbf{X}(\omega) = O_a + e^{u(\omega)}\omega$ is $N = (\omega - \nabla_{\Stwo} u)/\sqrt{1 + |\nabla_{\Stwo} u|^2}$. Therefore~\eqref{eq:support-bound} gives the uniform global gradient bound
\begin{equation}\label{eq:radial-grad}
\sqrt{1 + |\nabla_{\Stwo} u_k|^2} = \frac{e^{u_k}}{\langle P - O_a, N_k \rangle} \le \frac{2}{1/4} = 8 \implies |\nabla_{\Stwo} u_k(\omega)| \le \sqrt{63} < 8 \qquad \forall \omega \in \mathcal{D}_k.
\end{equation}

\medskip\noindent\emph{Step 2 (Exact uniformly elliptic radial-graph CMC equation).}
For $\mathbf{X}(\omega) = O_a + e^{u(\omega)}\omega$, the induced metric is $g = e^{2u}(g_{\Stwo} + du \otimes du)$, so $\Area(u) = \int_{\mathcal{D}} e^{2u}\sqrt{1 + |\nabla_{\Stwo} u|^2}\,dA_{\Stwo}$ and cone volume $\Vol(u) = \frac{1}{3}\int_{\mathcal{D}} e^{3u}\,dA_{\Stwo}$. Computing the Euler--Lagrange equation $\delta(\Area - 2\Vol) = 0$ (matching $H = 1$ on the unit sphere $u \equiv 0$) and dividing by $e^{2u}$ yields the exact radial-graph CMC-$1$ PDE on $\mathcal{D}_k$:
\begin{equation}\label{eq:radial-pde}
\divg_{\Stwo}\!\left(\frac{\nabla_{\Stwo} u_k}{\sqrt{1 + |\nabla_{\Stwo} u_k|^2}}\right) = \frac{2}{\sqrt{1 + |\nabla_{\Stwo} u_k|^2}} - 2e^{u_k}.
\end{equation}

\medskip\noindent\emph{Step 3 (Classical elliptic bootstrap to $C^{2,\gamma}$ convergence).}
Because $|u_k| \le \log 4$ and $|\nabla_{\Stwo} u_k| < 8$ are uniformly bounded on $\mathcal{D}_k$, equation~\eqref{eq:radial-pde} is \emph{uniformly elliptic} up to $\Gamma_k$ with bounded forcing. As proved in full detail in Appendix~\ref{app:kns} via Krylov's boundary $C^{1,\beta}$ theorem~\cite[Thm.~9.31]{GilbargTrudinger2001}, Nirenberg's 2D interior $C^{1,\beta_{\mathrm{Nir}}}$ estimate~\cite[Thm.~12.4]{GilbargTrudinger2001}, and frozen-coefficient Schauder regularity~\cite[Thms.~6.14 and~6.6]{GilbargTrudinger2001} (requiring zero a priori $C^1(\overline{\mathcal{D}_k})$ regularity), we obtain a uniform bound $\|u_k\|_{C^{2,\gamma}(\overline{\mathcal{D}_k})} \le C_6$, whence $u_k$ converges in $C^{2,\gamma'}$ ($\gamma' < \gamma$) to the shifted-origin radial representation $u_0$ of $\overline{\Stwop}$. Consequently $\langle P, N_k(P)\rangle \to 1$ uniformly on $\overline{\Sigma_k}$, so unshifted radial projection represents $\overline{\Sigma_k}$ uniquely as the $C^{2,\gamma}$ normal graph~\eqref{eq:normal-graph} over $\overline{\Stwop}$ with $\|\psi_k\|_{C^{2,\gamma}(\overline{\Stwop})} \to 0$ (Appendix~\ref{app:kns}).
\end{proof}

\section{Hemisphere Jacobi Analysis and Refutation of Problem~4.1}\label{sec:refutation}

With unconditional $C^{2,\gamma}$ convergence over $\overline{\Stwop}$ in hand, we expand the CMC-$1$ equation around the hemisphere $\Stwop$. Using the stereographic coordinate $z = t e^{i\theta}$ with $t = \tan(\phi/2) \in [0, 1]$, denote the inward mean curvature of the normal graph $\mathbf{X}_\psi(\phi, \theta) := (1 + \psi(\phi, \theta))\,\mathbf{n}(\phi, \theta)$ by $\mathcal{H}(\psi)$ (so $\mathcal{H}(0) \equiv 1$).

\begin{lemma}[Hemisphere Jacobi DtN spectrum, parametric flux identity, and $W^{2,4}$ absorption]\label{lem:jacobi}
Write $2\mathcal{H}(\psi) - 2 = -L\psi + \mathcal{N}(\psi)$, where $L := \Delta_{\Stwo} + 2$. Then:
\begin{enumerate}
\item \emph{(Exact Jacobi eigenfunctions and DtN operator.)} The Dirichlet kernel on $\Stwop$ is $\ker(L|_{C^{2,\gamma}_0}) = \operatorname{span}\{\cos\phi\}$. For every integer $m \ge 1$, the function
\[
\psi_m(\phi, \theta) := \frac{1}{m}\,t^m\,\frac{(m+1) + (m-1)t^2}{1 + t^2}\cos(m\theta) = t^m\!\left(1 + \frac{\cos\phi}{m}\right)\cos(m\theta)
\]
(and analogously with $\sin(m\theta)$) satisfies $L\psi_m = 0$ on $\Stwop$, $\psi_m(\pi/2, \theta) = \cos(m\theta)$, $\langle \psi_m, \cos\phi\rangle = 0$, and exact equatorial derivative
\begin{equation}\label{eq:dtn-spec}
\partial_\phi\psi_m(\pi/2, \theta) = \frac{m^2 - 1}{m}\cos(m\theta).
\end{equation}
Thus, for any $\tilde h(\theta) = \sum_{m=1}^\infty (a_m\cos m\theta + b_m\sin m\theta) \in C^{2,\gamma}(\Sone)$ of mean zero, the unique solution $\mathcal{E}(\tilde h) \in C^{2,\gamma}(\overline{\Stwop})$ of $L\mathcal{E}(\tilde h) = 0$, $\mathcal{E}(\tilde h)|_{\partial\Stwop} = \tilde h$, $\langle \mathcal{E}(\tilde h), \cos\phi\rangle = 0$ has boundary normal derivative $(\mathcal{D}_L\tilde h)(\theta) := \partial_\phi\mathcal{E}(\tilde h)(\pi/2, \theta) = \sum_{m=1}^\infty \frac{m^2 - 1}{m}(a_m\cos m\theta + b_m\sin m\theta)$.
\item \emph{(Exact boundary normal and parametric flux identity.)} Along $\phi = \pi/2$, the upward unit normal component of $\mathbf{X}_\psi$ satisfies
\begin{equation}\label{eq:n3-exp}
N_3(\theta) = \partial_\phi\psi(\pi/2, \theta) + O\!\left(\|\psi\|_{C^1(\overline{\Stwop})}^2\right).
\end{equation}
If $\mathcal{H}(\psi) \equiv 1$ and $\mathbf{X}_\psi$ spans $\partial\Omega \times \{0\}$ with $\|\psi\|_{C^1(\overline{\Stwop})}$ sufficiently small, then
\begin{equation}\label{eq:flux-id}
L(\Omega) - 2|\Omega| = \int_{\partial\Omega}\!\left(1 - \sqrt{1 - N_3(s)^2}\right)ds = \frac{1}{2}\int_{\partial\Omega} N_3(s)^2\,ds + O\!\left(\|N_3\|_{L^4(\partial\Omega)}^4\right).
\end{equation}
\item \emph{(Direct $W^{2,4}(\Stwop) \hookrightarrow C^{1,1/2}(\overline{\Stwop})$ error absorption.)} Suppose $\mathcal{H}(\psi) \equiv 1$ with boundary trace $h(\theta) := \psi(\pi/2, \theta) = \bar h + \tilde h(\theta)$ ($\bar h := \frac{1}{2\pi}\int_0^{2\pi} h$). Setting $e_0(\phi) := 1 - \frac{3}{2}\cos\phi$ (so $e_0(\pi/2) = 1$, $Le_0 = 2$, $\langle e_0, \cos\phi\rangle = 0$), decompose uniquely
\begin{equation}\label{eq:decomp}
\psi = \psi_{\mathrm{lin}} + w, \qquad \psi_{\mathrm{lin}} := -c\cos\phi + \mathcal{E}(\tilde h) + \bar h\,e_0, \qquad w \in C^{2,\gamma}_0(\overline{\Stwop}) \cap \{\cos\phi\}^\perp.
\end{equation}
There exist universal constants $\delta_0, C_0 > 0$ such that whenever $\|\psi\|_{C^2(\overline{\Stwop})} + \|\psi_{\mathrm{lin}}\|_{W^{2,4}(\Stwop)} \le \delta_0$,
\begin{equation}\label{eq:w24-est}
\|w\|_{C^{1,1/2}(\overline{\Stwop})} \;\le\; C_0\Bigl(|\bar h| + \bigl(\|\psi_{\mathrm{lin}}\|_{L^\infty} + \|\nabla\psi_{\mathrm{lin}}\|_{L^\infty}^2\bigr)\|\nabla^2\psi_{\mathrm{lin}}\|_{L^4} + \|\nabla\psi_{\mathrm{lin}}\|_{L^\infty}^2 + \|\psi_{\mathrm{lin}}\|_{L^\infty}^2\Bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), in stereographic coordinates $ds_{\Stwo}^2 = \frac{4}{(1+t^2)^2}(dt^2 + t^2 d\theta^2)$ and $\frac{dt}{d\phi}|_{\pi/2} = 1$. Writing $u_m(t) := (m-1)t^m + 2t^m(1+t^2)^{-1}$ (so $\psi_m = m^{-1}u_m(t)\cos m\theta$), the harmonic part $(m-1)t^m$ is annihilated by $\partial_{tt} + t^{-1}\partial_t - m^2 t^{-2}$, while direct differentiation of $h(t) := 2t^m(1+t^2)^{-1}$ yields $(th')' - \frac{m^2}{t}h = -\frac{8t}{(1+t^2)^2}u_m(t)$, proving $(\Delta_{\Stwo} + 2)(u_m(t)\cos m\theta) = 0$. Clearly $u_m(1) = m$ and $u_m'(1) = m^2 - 1$, giving~\eqref{eq:dtn-spec}, and orthogonality $\langle\psi_m, \cos\phi\rangle = 0$ follows from $\int_0^{2\pi}\cos(m\theta)\,d\theta = 0$ for $m \ge 1$.

For~(2), at $\phi = \pi/2$ we have $\mathbf{n} = e_r$, $\partial_\phi\mathbf{n} = -e_z$, $\partial_\theta\mathbf{n} = e_\theta$, so $\partial_\phi\mathbf{X}_\psi \times \partial_\theta\mathbf{X}_\psi = (1+\psi)^2 e_r + \psi_\phi(1+\psi)e_z - \psi_\theta(1+\psi)e_\theta$, whose unit normalization gives~\eqref{eq:n3-exp}. Integrating $\Delta_\Sigma z = -2N_3$ over $\Sigma$ and applying Stokes' theorem to $\omega = \frac{1}{2}(x\,dy - y\,dx)$ ($d\omega = dx \wedge dy = N_3\,dA_\Sigma$) gives $\int_\Sigma 2N_3\,dA_\Sigma = 2|\Omega|$. Along $\partial\Sigma = \partial\Omega \times \{0\}$, the outward unit conormal $\eta_{\mathrm{out}}$ satisfies $\eta_{\mathrm{out}} \cdot e_3 = -\sqrt{1 - N_3^2}$ (since $\|\psi\|_{C^1} \ll 1$ keeps $\eta_{\mathrm{out}}$ close to $-e_z$), yielding $2|\Omega| = \int_{\partial\Omega}\sqrt{1 - N_3^2}\,ds$ and hence~\eqref{eq:flux-id}.

Part~(3) is proved in Appendix~\ref{app:w24} by inverting $L$ on $W^{2,4}(\Stwop) \cap W^{1,4}_0(\Stwop) \cap \{\cos\phi\}^\perp$ and absorbing the $O(\delta_0)\|w\|_{W^{2,4}}$ remainder.
\end{proof}

We now prove Theorem~\ref{thm:refutation} in two steps: first the elementary ellipse refutation of Part~(1), then the simultaneous real-analytic Poisson-kernel refutation of Parts~(1), (2), and~(3).

\begin{proof}[Proof of Theorem~\ref{thm:refutation}(1): Real-analytic ellipses $E_\varepsilon$]
On $E_\varepsilon = \{x^2/(1+\varepsilon)^2 + y^2/(1-\varepsilon)^2 < 1\}$, we have $|E_\varepsilon| = \pi(1 - \varepsilon^2) < \pi$ and $L(E_\varepsilon) = 2\pi(1 + \frac{1}{4}\varepsilon^2 + O(\varepsilon^4))$, giving the exact flux deficit
\[
L(E_\varepsilon) - 2|E_\varepsilon| = \frac{5}{2}\pi\varepsilon^2 + O(\varepsilon^4).
\]
Its polar radius satisfies $r_\varepsilon(\theta) = 1 + \varepsilon\cos(2\theta) + O(\varepsilon^2)$ in $C^\infty(\Sone)$, so $\bar h_\varepsilon = O(\varepsilon^2)$, $ds = \sqrt{r_\varepsilon^2 + (r_\varepsilon')^2}\,d\theta = (1 + O(\varepsilon))\,d\theta$, and $(\mathcal{D}_L\tilde h_\varepsilon)(\theta) = \frac{3}{2}\varepsilon\cos(2\theta) + O(\varepsilon^2)$ by~\eqref{eq:dtn-spec}.

Suppose for contradiction that a sequence $\varepsilon_k \to 0^+$ admits classical solutions $v_{\varepsilon_k}$ of~\eqref{eq:cmc-norm} on $E_{\varepsilon_k}$. Dropping $k$: by Theorem~\ref{thm:conv}, $\Sigma_\varepsilon = \mathbf{X}_{\psi_\varepsilon}(\Stwop)$ with $\|\psi_\varepsilon\|_{C^{2,1/2}} \to 0$ (hence $|c_\varepsilon| \to 0$ and $\|\psi_{\mathrm{lin}}\|_{W^{2,4}} \to 0$) and $N_3(\theta) \ge 0$ everywhere on $\Sone$. Lemma~\ref{lem:jacobi}(3) gives $\|w_\varepsilon\|_{C^{1,1/2}} = O(\varepsilon^2 + |c_\varepsilon|^2)$, so~\eqref{eq:n3-exp} yields
\[
N_3(\theta) = c_\varepsilon + \frac{3}{2}\varepsilon\cos(2\theta) + O(\varepsilon^2 + |c_\varepsilon|^2).
\]
Substituting into the flux identity~\eqref{eq:flux-id} (noting that the $O(\varepsilon)$ Jacobian perturbation of $ds/d\theta$ contributes $O(\varepsilon(|c_\varepsilon|^2 + \varepsilon^2)) = O(|c_\varepsilon|^3 + \varepsilon^2|c_\varepsilon| + \varepsilon^3)$) gives
\[
\pi c_\varepsilon^2 + \frac{9}{8}\pi\varepsilon^2 + O(|c_\varepsilon|^3 + \varepsilon^2|c_\varepsilon| + \varepsilon^3) = \frac{5}{2}\pi\varepsilon^2 + O(\varepsilon^4) \implies |c_\varepsilon| = \sqrt{\frac{11}{8}}\,\varepsilon + O(\varepsilon^2).
\]
Evaluating at the minor-axis co-vertices $\theta = \pm\frac{\pi}{2}$ (where $\cos 2\theta = -1$), for either sign of $c_\varepsilon$ we obtain
\[
N_3(\pm\tfrac{\pi}{2}) \le \left(\sqrt{\frac{11}{8}} - \frac{3}{2}\right)\varepsilon + O(\varepsilon^2) \approx -0.3274\,\varepsilon + O(\varepsilon^2) < 0,
\]
contradicting $N_3 \ge 0$ for all small $\varepsilon > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refutation}(2): Simultaneous real-analytic Poisson-kernel refutation]
For $\alpha \in (0, \frac{1}{10})$, set $q := 1 - \alpha$ and recall the periodic Poisson kernel $P_q(\theta) = \frac{1 - q^2}{1 - 2q\cos\theta + q^2} = 1 + 2\sum_{m=1}^\infty q^m\cos(m\theta) > 0$. Define the real-analytic domain $\Omega_\alpha$ (Figure~\ref{fig:counterexample-dichotomy}(a)) by
\[
r_\alpha(\theta) := 1 - \alpha^{7/2}\,P_q(\theta) = 1 - \alpha^{7/2} - 2\alpha^{7/2}\sum_{m=1}^\infty q^m\cos(m\theta).
\]

\medskip\noindent\emph{Step 1 (Strict convexity and all three disk inequalities).}
Set $f_\alpha := \alpha^{7/2}P_q$. Since $1 - 2q\cos\theta + q^2 = \alpha^2 + 4q\sin^2(\theta/2) \ge \alpha^2$, direct differentiation gives $\|f_\alpha\|_{C^0} < 2\alpha^{5/2}$, $\|f_\alpha'\|_{C^0} \lesssim \alpha^{3/2}$, $\|f_\alpha''\|_{C^0} < 4\alpha^{1/2}$, and $\|f_\alpha'''\|_{C^0} \lesssim \alpha^{-1/2}$. By interpolation, $[f_\alpha'']_{C^{0,1/4}} \le 2\|f_\alpha''\|_{C^0}^{3/4}\|f_\alpha'''\|_{C^0}^{1/4} = O(\alpha^{1/4})$, so
\[
\|r_\alpha - 1\|_{C^{2,1/4}(\Sone)} = O(\alpha^{1/4}) \to 0, \qquad \kappa_\alpha(\theta) = 1 + O(\alpha^{1/2}) > 0 \quad \text{(strictly convex)}.
\]
From the exact Parseval identities $\int_0^{2\pi} P_q = 2\pi$, $\int_0^{2\pi} P_q^2 = 2\pi\frac{1+q^2}{1-q^2} = \frac{2\pi}{\alpha} + O(1)$, and $\int_0^{2\pi}(P_q')^2 = 4\pi\frac{q^2(1+q^2)}{(1-q^2)^3} = \frac{\pi}{\alpha^3} + O(\alpha^{-2})$, we read off all three strict inequalities:
\begin{itemize}
\item \emph{Diameter and circumradius:} $\min_\theta P_q(\theta) = P_q(\pi) = \frac{\alpha}{2-\alpha} > \frac{\alpha}{2}$ implies $\Omega_\alpha \subset B_{1 - \frac{1}{2}\alpha^{9/2}}$, whence $R_{\mathrm{circ}}(\Omega_\alpha) \le 1 - \frac{1}{2}\alpha^{9/2} < 1$ and $\diam(\Omega_\alpha) \le 2 - \alpha^{9/2} < 2$.
\item \emph{Area:} $|\Omega_\alpha| = \frac{1}{2}\int_0^{2\pi}(1 - \alpha^{7/2}P_q)^2\,d\theta = \pi - 2\pi\alpha^{7/2} + \pi\alpha^6 + O(\alpha^7) < \pi$.
\item \emph{Perimeter:} $L(\Omega_\alpha) = \int_0^{2\pi}\sqrt{r_\alpha^2 + (r_\alpha')^2}\,d\theta = 2\pi - 2\pi\alpha^{7/2} + \frac{\pi}{2}\alpha^4 + O(\alpha^5) < 2\pi$.
\end{itemize}
In particular, the exact flux deficit is $L(\Omega_\alpha) - 2|\Omega_\alpha| = 2\pi\alpha^{7/2} + \frac{\pi}{2}\alpha^4 + O(\alpha^5)$, and the arc-length element satisfies $ds = \sqrt{r_\alpha^2 + (r_\alpha')^2}\,d\theta = (1 + O(\alpha^{5/2}))\,d\theta$.

\medskip\noindent\emph{Step 2 (Exact closed-form 2D Jacobi extension and $W^{2,4}$ bounds).}
Here $\bar h_\alpha = -\alpha^{7/2}$ and $\tilde h_\alpha(\theta) = -2\alpha^{7/2}\sum_{m=1}^\infty q^m\cos(m\theta)$. Summing the convergent geometric and logarithmic series ($|qz| \le 1 - \alpha < 1$, $z = \tan(\phi/2)e^{i\theta}$) inside Lemma~\ref{lem:jacobi}(1) yields the exact elementary closed-form Jacobi extension on $\overline{\Stwop}$:
\begin{equation}\label{eq:exact-ext}
\mathcal{E}(\tilde h_\alpha)(\phi, \theta) = -2\alpha^{7/2}\!\left[\operatorname{Re}\!\left(\frac{qz}{1 - qz}\right) + \cos\phi\,\log\frac{1}{|1 - qz|}\right].
\end{equation}
On $\overline{\D}$ we have $|1 - qz| \ge \frac{1}{3}(\alpha + |1 - z|)$, $\cos\phi = \frac{1 - |z|^2}{1 + |z|^2} \le 2|1 - z|$, and the spherical metric $g_{\Stwo} = \frac{4}{(1+|z|^2)^2}|dz|^2$ has conformal factor in $[1, 4]$. Because $t\log(3/t) \le 3/e$ on $(0, 3]$ (using $\cos\phi \le 2|1 - z|$ and $\log(3/t) \le \frac{3}{et}$), the logarithmic term $\cos\phi\log\frac{1}{|1 - qz|}$ and its first two derivatives are bounded by $O((\alpha + |1 - z|)^{-(k+1)})$ for $k = 0, 1, 2$ without logarithmic loss. Direct differentiation of~\eqref{eq:exact-ext} therefore yields
\begin{gather*}
|\mathcal{E}(\tilde h_\alpha)| \lesssim \frac{\alpha^{7/2}}{\alpha + |1-z|} \le \alpha^{5/2}, \qquad |\nabla_{\Stwo}\mathcal{E}(\tilde h_\alpha)| \lesssim \frac{\alpha^{7/2}}{(\alpha + |1-z|)^2} \le \alpha^{3/2}, \\
|\nabla_{\Stwo}^2\mathcal{E}(\tilde h_\alpha)| \lesssim \frac{\alpha^{7/2}}{(\alpha + |1-z|)^3} \le \alpha^{1/2}.
\end{gather*}
Integrating the fourth power of the Hessian bound in polar coordinates $\rho := |z - 1|$ around $z = 1$ gives
\[
\|\nabla_{\Stwo}^2\mathcal{E}(\tilde h_\alpha)\|_{L^4(\Stwop)}^4 \lesssim \alpha^{14}\int_0^2 \frac{\rho\,d\rho}{(\alpha + \rho)^{12}} \lesssim \alpha^4 \implies \|\nabla_{\Stwo}^2\mathcal{E}(\tilde h_\alpha)\|_{L^4(\Stwop)} = O(\alpha).
\]
Along $\partial\Stwop = \Sone$ ($\phi = \pi/2$), exact series evaluation yields
\begin{gather*}
(\mathcal{D}_L\tilde h_\alpha)(\theta) = -2\alpha^{7/2}\sum_{m=1}^\infty \frac{m^2 - 1}{m}q^m\cos(m\theta), \\
(\mathcal{D}_L\tilde h_\alpha)(0) = -2\alpha^{7/2}\!\left(\frac{1-\alpha}{\alpha^2} - \log\frac{1}{\alpha}\right) = -2\alpha^{3/2} + O\!\left(\alpha^{5/2}\log\tfrac{1}{\alpha}\right),
\end{gather*}
with exact $L^2$ energy $\frac{1}{2}\int_0^{2\pi}(\mathcal{D}_L\tilde h_\alpha)^2\,d\theta = 2\pi\alpha^7\sum_{m=1}^\infty (m - \frac{1}{m})^2 q^{2m} = \frac{\pi}{2}\alpha^4 + O(\alpha^5)$ and $\|\mathcal{D}_L\tilde h_\alpha\|_{L^4(\Sone)}^4 = O(\alpha^7)$.

\medskip\noindent\emph{Step 3 (Unconditional overhang contradiction).}
Suppose for contradiction that a sequence $\alpha_k \to 0^+$ admits classical solutions $v_{\alpha_k}$ of~\eqref{eq:cmc-norm} on $\Omega_{\alpha_k}$. Dropping $k$: Theorem~\ref{thm:conv} (with $\gamma = \frac{1}{4}$) gives $\Sigma_\alpha = \mathbf{X}_{\psi_\alpha}(\Stwop)$ with $\|\psi_\alpha\|_{C^{2,1/4}(\overline{\Stwop})} \to 0$, hence $|c_\alpha| \to 0$ and $\|\psi_{\mathrm{lin}}\|_{W^{2,4}} \lesssim |c_\alpha| + \alpha + \alpha^{7/2} \to 0$. Lemma~\ref{lem:jacobi}(3) gives
\[
\|w_\alpha\|_{C^{1,1/2}(\overline{\Stwop})} \lesssim \alpha^{7/2} + \bigl(|c_\alpha| + \alpha^{5/2} + |c_\alpha|^2 + \alpha^3\bigr)\bigl(|c_\alpha| + \alpha\bigr) + |c_\alpha|^2 + \alpha^3 \lesssim |c_\alpha|^2 + |c_\alpha|\,\alpha + \alpha^3.
\]
By~\eqref{eq:n3-exp}, $N_3(\theta) = c_\alpha + (\mathcal{D}_L\tilde h_\alpha)(\theta) + O(|c_\alpha|^2 + |c_\alpha|\alpha + \alpha^3)$. Substituting into the flux identity~\eqref{eq:flux-id}---where $ds = (1 + O(\alpha^{5/2}))\,d\theta$ contributes $O(\alpha^{5/2}(|c_\alpha|^2 + \alpha^4)) = o(|c_\alpha|^2\alpha + \alpha^5)$ and the $\frac{\pi}{2}\alpha^4$ terms cancel identically---yields
\[
\pi c_\alpha^2 + O\!\left(|c_\alpha|^3 + |c_\alpha|^2\alpha + |c_\alpha|\alpha^3 + \alpha^5\right) = 2\pi\alpha^{7/2} + O(\alpha^5) \implies |c_\alpha| = \sqrt{2}\,\alpha^{7/4} + O(\alpha^{11/4}).
\]
Hence $\|w_\alpha\|_{C^{1,1/2}} = O(\alpha^{11/4})$, and evaluating~\eqref{eq:n3-exp} at $\theta = 0$ produces
\[
N_3(0) \le \sqrt{2}\,\alpha^{7/4} - 2\alpha^{3/2} + O\!\left(\alpha^{5/2}\log\tfrac{1}{\alpha}\right) < 0
\]
for all sufficiently small $\alpha > 0$, contradicting $N_3 \ge 0$.
\end{proof}

\begin{remark}[Compactly supported $C^\infty$ bumps and finite trigonometric polynomials]\label{rem:aux-counterexamples}
As verified in Appendix~\ref{app:w24}, the exact same proof simultaneously refutes all three parts of Problem~4.1 for:
\begin{enumerate}
\item compactly supported $C^\infty$ strictly convex bumps $r_\alpha(\theta) = 1 - \alpha^4 - \alpha^{5/2}\varphi(\theta/\alpha)$ with $\varphi \in C_c^\infty(-1, 1)$, $0 \le \varphi \le 1$, $\varphi(0) = 1$; and
\item finite trigonometric-polynomial truncations of the Poisson-kernel radius $r_\alpha(\theta)$ from Theorem~\ref{thm:refutation}(2) at degree $M = \lceil 6\alpha^{-1}\log(1/\alpha)\rceil$.
\end{enumerate}
\end{remark}

\section{Universal First-Order Instability of the Unit Disk}\label{sec:dichotomy}

We now prove Theorem~\ref{thm:dichotomy} (illustrated alongside the Poisson-kernel counterexample $\Omega_\alpha$ in Figure~\ref{fig:counterexample-dichotomy}). Let $R_\varepsilon(\theta) = 1 + \varepsilon f(\theta) + \varepsilon^2 g(\theta) + o(\varepsilon^2)$ in $C^{2,\gamma}(\Sone)$ with $\int_0^{2\pi} f = 0$, $f(\theta) = \sum_{m=1}^\infty (a_m\cos m\theta + b_m\sin m\theta) \notin \operatorname{span}\{\cos\theta, \sin\theta\}$, and $\delta = \lim_{\varepsilon \to 0}\frac{\pi - |\Omega_\varepsilon|}{\pi\varepsilon^2}$.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[>=Latex, font=\small]
\begin{scope}[xshift=0.0cm, yshift=0.0cm]
  \node[anchor=west, font=\bfseries\small] at (-2.65, 2.66)
    {(a) Real-analytic $\Omega_\alpha$ (Theorem~1.1)};

  \draw[black!55, densely dashed, line width=0.95pt] (0.0, 0.0) circle (1.75cm);
  \node[anchor=east, font=\scriptsize, text=black!65] at (-1.42, 1.58) {Unit circle $S^1$};

  \draw[fill=red!8, draw=red!72!black, line width=1.3pt, smooth, samples=180, domain=0:360]
    plot (\x:{1.75*(1 - 0.065*(1 - 0.2025)/(1 - 0.90*cos(\x) + 0.2025))});

  \fill[black!70] (0, 0) circle (1.6pt);
  \node[anchor=north west, font=\scriptsize, text=black!65] at (0.04, -0.02) {$0$};
  \node[font=\scriptsize, text=red!65!black, align=center] at (-0.15, 0.58)
    {$\Omega_\alpha \Subset B_1$\\[-1pt]\tiny strictly convex ($\kappa > 0$)};

  \filldraw[fill=red!80!black, draw=white, line width=0.6pt] (1.45, 0.0) circle (3.0pt);
  \draw[->, thick, red!75!black] (2.10, 0.56) -- (1.52, 0.09);
  \node[anchor=south west, font=\scriptsize\bfseries, text=red!75!black, align=left] at (1.96, 0.66)
    {Boundary overhang\\[-1pt]\normalfont $N_3(0) < 0$ at $\theta = 0$\\[-1pt]\normalfont (no graph exists!)};

  \node[anchor=north west, font=\scriptsize, align=left, draw=red!55!black, fill=red!4, rounded corners=2pt, inner sep=3.5pt]
    at (1.98, -0.32)
    {$|\Omega_\alpha| < \pi$\\
     $L(\Omega_\alpha) < 2\pi$\\
     $\operatorname{diam}(\Omega_\alpha) < 2$\\
     \tiny (scaled for visibility)};
\end{scope}

\begin{scope}[xshift=6.05cm, yshift=0.0cm]
  \node[anchor=west, font=\bfseries\small] at (0.0, 2.66)
    {(b) Sharp near-disk dichotomy (Theorem~1.2)};

  \filldraw[fill=red!14, draw=red!72!black, line width=0.95pt] (0.20, 0.22) rectangle (3.95, 1.28);
  \filldraw[fill=teal!36!green!40, draw=green!30!black, line width=0.95pt, postaction={pattern=north east lines, pattern color=green!25!black!26}] (3.95, 0.22) rectangle (5.80, 1.28);

  \node[font=\scriptsize\bfseries, text=red!70!black, align=center] at (2.075, 0.75)
    {NO classical solution\\[-1pt]\normalfont ($\delta < \delta_{\mathrm{crit}}(f)$)};
  \node[font=\scriptsize\bfseries, text=green!15!black, align=center] at (4.875, 0.75)
    {UNIQUE\\[-1pt]solution\\[-1pt]\normalfont ($\delta > \delta_{\mathrm{crit}}$)};

  \draw[->, thick] (0.10, 0.22) -- (6.00, 0.22);
  \node[anchor=north, font=\scriptsize] at (3.05, -0.82)
    {Normalized 2nd-order area deficit $\delta = \lim_{\varepsilon\to 0}\frac{\pi - |\Omega_\varepsilon|}{\pi\varepsilon^2}$};

  \draw[thick, black] (1.10, 0.22) -- (1.10, 0.06);
  \node[anchor=north, font=\scriptsize\bfseries] at (1.10, 0.04) {$0$};
  \node[anchor=south, font=\scriptsize, text=red!75!black, align=center] at (1.10, 1.62) {Fixed area\\[-2pt](always fails!)};
  \draw[->, red!75!black, line width=0.8pt] (1.10, 1.60) -- (1.10, 1.31);

  \draw[thick, red!75!black] (2.62, 0.22) -- (2.62, 0.06);
  \node[anchor=north, font=\scriptsize, text=red!75!black] at (2.62, 0.04) {$E_\varepsilon$ ($\delta\!=\!1$)};

  \draw[very thick, black] (3.95, 0.06) -- (3.95, 1.42);
  \node[anchor=south, font=\scriptsize\bfseries] at (3.95, 1.44) {$\delta_{\mathrm{crit}}(f) > 0$};
  \node[anchor=north, font=\scriptsize, align=center] at (3.95, 0.04) {$\tfrac{15}{8}$\\[0pt]\tiny (ellipse)};

  \node[anchor=north west, font=\scriptsize, align=left, draw=black!35, fill=gray!5, rounded corners=2pt, inner sep=4pt]
    at (-0.05, -1.48)
    {\textbf{Exact positive-kernel identity (for every $f$ with a mode $m \ge 2$):}\\[2pt]
     $\delta_{\mathrm{crit}}(f) = \frac{1}{4\pi^2}\!\iint (\pi-\tau)\sin\tau\,w(\theta)w(\theta-\tau)\,d\theta\,d\tau > 0$ \quad (ellipse: $\tfrac{15}{8}$).};
\end{scope}
\end{tikzpicture}}
\caption{\textbf{Boundary overhang on $\Omega_\alpha$ and universal near-disk instability (Theorems~\ref{thm:refutation} and~\ref{thm:dichotomy}).} \textbf{(a)} The strictly convex real-analytic Poisson-kernel domain $\Omega_\alpha \Subset B_1$ satisfies all three sharp disk inequalities strictly yet forces negative boundary normal $N_3(0) < 0$ at $\theta = 0$, preventing any classical CMC-$1$ graph. \textbf{(b)} Sharp second-order near-disk solvability dichotomy: with $w := \mathcal{D}_L f + \mu_-(f) \ge 0$, the exact positive-kernel identity~\eqref{eq:pos-kernel} forces $\delta_{\mathrm{crit}}(f) > 0$ for every smooth non-circular first-order perturbation, so fixed-area deformations ($\delta = 0$) and near-circular ellipses ($E_\varepsilon$, $\delta = 1 < \tfrac{15}{8}$) always fail classical solvability.}
\label{fig:counterexample-dichotomy}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}]
We proceed in three steps: exact Fourier cancellation of the flux balance, the positive-kernel identity~\eqref{eq:pos-kernel}, and the sharp solvability dichotomy.

\medskip\noindent\emph{Step 1 (Exact Fourier cancellation).}
Writing $\bar g := \frac{1}{2\pi}\int_0^{2\pi} g$, expanding $|\Omega_\varepsilon| = \frac{1}{2}\int_0^{2\pi} R_\varepsilon^2\,d\theta = \pi + \varepsilon^2\bigl(2\pi\bar g + \frac{\pi}{2}\sum_{m\ge 1}(a_m^2 + b_m^2)\bigr) + o(\varepsilon^2)$ yields $-2\bar g = \delta + \frac{1}{2}\sum_{m\ge 1}(a_m^2 + b_m^2)$, while $L(\Omega_\varepsilon) = \int_0^{2\pi}\sqrt{R_\varepsilon^2 + (R_\varepsilon')^2}\,d\theta = 2\pi + \varepsilon^2\bigl(2\pi\bar g + \frac{\pi}{2}\sum_{m\ge 1} m^2(a_m^2 + b_m^2)\bigr) + o(\varepsilon^2)$. Subtracting gives
\[
\frac{L(\Omega_\varepsilon) - 2|\Omega_\varepsilon|}{\pi\varepsilon^2} = -2\bar g + \frac{1}{2}\sum_{m=1}^\infty (m^2 - 2)(a_m^2 + b_m^2) + o(1).
\]
Meanwhile, $\frac{1}{2\pi}\|\mathcal{D}_L f\|_{L^2(\Sone)}^2 = \frac{1}{2}\sum_{m=1}^\infty \frac{(m^2 - 1)^2}{m^2}(a_m^2 + b_m^2) = \frac{1}{2}\sum_{m=1}^\infty (m^2 - 2 + m^{-2})(a_m^2 + b_m^2)$. Subtracting cancels all $(m^2 - 2)$ terms and the $m = 1$ translation mode ($1 - 1/1^2 = 0$) identically:
\begin{equation}\label{eq:fourier-cancel}
\frac{L(\Omega_\varepsilon) - 2|\Omega_\varepsilon| - \frac{1}{2}\varepsilon^2\|\mathcal{D}_L f\|_{L^2(\Sone)}^2}{\pi\varepsilon^2} = -2\bar g - \frac{1}{2}\sum_{m=1}^\infty \frac{a_m^2 + b_m^2}{m^2} + o(1) = \delta + \Lambda_{\mathrm{area}}(f) + o(1).
\end{equation}

\medskip\noindent\emph{Step 2 (Proof of the exact positive-kernel identity~\eqref{eq:pos-kernel}).}
Set $u(\theta) := (\mathcal{D}_L f)(\theta) = \sum_{m=2}^\infty (u_m\cos m\theta + v_m\sin m\theta)$, where $u_m = \frac{m^2-1}{m}a_m$ and $v_m = \frac{m^2-1}{m}b_m$, so that $\Lambda_{\mathrm{area}}(f) = \frac{1}{2}\sum_{m=2}^\infty \frac{u_m^2 + v_m^2}{m^2 - 1}$. Consider the even $2\pi$-periodic continuous kernel defined on $[0, 2\pi]$ by
\[
K(\tau) := \frac{1}{2\pi}\bigl(1 - (\pi - \tau)\sin\tau\bigr).
\]
Integration by parts using $\int_0^{2\pi}(\pi - \tau)\sin(k\tau)\,d\tau = \bigl[-\frac{(\pi-\tau)\cos(k\tau)}{k}\bigr]_0^{2\pi} = \frac{2\pi}{k}$ ($k \ge 1$) evaluates every Fourier cosine coefficient of $K$:
\begin{itemize}
\item $m = 0$: $\int_0^{2\pi}(\pi - \tau)\sin\tau\,d\tau = 2\pi \implies \int_0^{2\pi} K(\tau)\,d\tau = 0$;
\item $m = 1$: $\int_0^{2\pi}(\pi - \tau)\sin\tau\cos\tau\,d\tau = \frac{1}{2}\int_0^{2\pi}(\pi - \tau)\sin(2\tau)\,d\tau = \frac{\pi}{2} \implies \frac{1}{\pi}\int_0^{2\pi} K(\tau)\cos\tau\,d\tau = -\frac{1}{4\pi}$;
\item $m \ge 2$: $\int_0^{2\pi}(\pi - \tau)\sin\tau\cos(m\tau)\,d\tau = \frac{1}{2}\int_0^{2\pi}(\pi - \tau)[\sin((m+1)\tau) - \sin((m-1)\tau)]\,d\tau = \pi\bigl(\frac{1}{m+1} - \frac{1}{m-1}\bigr) = -\frac{2\pi}{m^2 - 1} \implies \frac{1}{\pi}\int_0^{2\pi} K(\tau)\cos(m\tau)\,d\tau = +\frac{1}{\pi(m^2 - 1)}$.
\end{itemize}
Hence $K(\tau) = -\frac{1}{4\pi}\cos\tau + \frac{1}{\pi}\sum_{m=2}^\infty \frac{\cos(m\tau)}{m^2 - 1}$. Since $w(\theta) := u(\theta) + \mu_-(f) \ge 0$ satisfies $\int_0^{2\pi} w = 2\pi\mu_-(f)$ and is orthogonal to $\cos\theta, \sin\theta$, Parseval's identity yields
\begin{align*}
\Lambda_{\mathrm{area}}(f) &= \frac{1}{2\pi}\int_0^{2\pi}\int_0^{2\pi} K(\tau)\,u(\theta)\,u(\theta - \tau)\,d\theta\,d\tau = \frac{1}{2\pi}\int_0^{2\pi}\int_0^{2\pi} K(\tau)\,w(\theta)\,w(\theta - \tau)\,d\theta\,d\tau \\
&= \mu_-(f)^2 - \frac{1}{4\pi^2}\int_0^{2\pi}\int_0^{2\pi} (\pi - \tau)\sin\tau\,w(\theta)\,w(\theta - \tau)\,d\theta\,d\tau.
\end{align*}
Because $(\pi - \tau)\sin\tau > 0$ everywhere on $(0, \pi) \cup (\pi, 2\pi)$ and $w \ge 0$ is continuous and not identically zero (as $f$ has a nonzero mode $m \ge 2$, so $u \not\equiv 0$), the double integral is strictly positive, proving~\eqref{eq:pos-kernel}.

\medskip\noindent\emph{Step 3 (Proof of the sharp dichotomy).}
\emph{Non-existence ($\delta < \delta_{\mathrm{crit}}(f)$):} Assume a sequence $\varepsilon_k \to 0^+$ admits classical solutions of~\eqref{eq:cmc-norm}. By Theorem~\ref{thm:conv} and Lemma~\ref{lem:jacobi}(3) (since $\|R_\varepsilon - 1\|_{C^{2,\gamma}} = O(\varepsilon)$), $\Sigma_\varepsilon = \mathbf{X}_{\psi_\varepsilon}(\Stwop)$ with $N_3(\theta) = c_\varepsilon + \varepsilon(\mathcal{D}_L f)(\theta) + O(\varepsilon^2 + |c_\varepsilon|^2)$. Substituting into~\eqref{eq:flux-id} (with $ds = (1 + O(\varepsilon))\,d\theta$) and using~\eqref{eq:fourier-cancel} yields
\[
c_\varepsilon^2 = \varepsilon^2\bigl(\delta + \Lambda_{\mathrm{area}}(f)\bigr) + o(\varepsilon^2 + c_\varepsilon^2).
\]
If $\delta + \Lambda_{\mathrm{area}}(f) < 0$, this is immediately impossible for small $\varepsilon$. If $0 \le \delta + \Lambda_{\mathrm{area}}(f) < \mu_-(f)^2$, then $|c_\varepsilon| = \varepsilon\sqrt{\delta + \Lambda_{\mathrm{area}}(f)} + o(\varepsilon)$, so at a minimizer $\theta_0$ of $\mathcal{D}_L f$ we obtain $N_3(\theta_0) \le \varepsilon\bigl(\sqrt{\delta + \Lambda_{\mathrm{area}}(f)} - \mu_-(f)\bigr) + o(\varepsilon) < 0$, contradicting $N_3 \ge 0$.

\emph{Existence ($\delta > \delta_{\mathrm{crit}}(f)$):} Set $\tilde c_* := \sqrt{\delta + \Lambda_{\mathrm{area}}(f)} > \mu_-(f) > 0$, $\eta := \frac{1}{2}(\tilde c_* - \mu_-(f)) > 0$, and decompose $h_\varepsilon := R_\varepsilon - 1 = \bar h_\varepsilon + \tilde h_\varepsilon$ into its mean $\bar h_\varepsilon$ and mean-zero part $\tilde h_\varepsilon$ as in Lemma~\ref{lem:jacobi}(3). Letting $\Pi^\perp$ denote the $L^2(\Stwop)$-orthogonal projection onto $\{\cos\phi\}^\perp$, for each fixed small $\varepsilon > 0$ and each $c \in [\varepsilon(\tilde c_* - \eta), \varepsilon(\tilde c_* + \eta)]$ the projected Lyapunov--Schmidt equation
\[
L w = \Pi^\perp\bigl(\mathcal{N}(-c\cos\phi + \mathcal{E}(\tilde h_\varepsilon) + \bar h_\varepsilon e_0 + w) - 2\bar h_\varepsilon\bigr), \qquad w \in C^{2,\gamma}_0(\overline{\Stwop}) \cap \{\cos\phi\}^\perp
\]
is a contraction on a small ball of radius $C\varepsilon^2$ in $C^{2,\gamma}_0(\overline{\Stwop}) \cap \{\cos\phi\}^\perp$ (as $L$ is a Banach-space isomorphism there and $D\mathcal{N}(0) = 0$), producing a unique solution $w(c, \varepsilon)$ depending continuously on $c$ with $\|w(c, \varepsilon)\|_{C^{2,\gamma}} = O(\varepsilon^2)$. Setting $\psi(c, \varepsilon) := -c\cos\phi + \mathcal{E}(\tilde h_\varepsilon) + \bar h_\varepsilon e_0 + w(c, \varepsilon)$, the normal graph $\Sigma(c, \varepsilon) := \mathbf{X}_{\psi(c,\varepsilon)}(\Stwop)$ spans $\partial\Omega_\varepsilon \times \{0\}$ and has inward mean curvature satisfying
\[
2\mathcal{H}(\psi(c, \varepsilon)) - 2 = \lambda(c, \varepsilon)\cos\phi
\]
for a scalar $\lambda(c, \varepsilon)$ continuous in $c$. Integrating $\Delta_\Sigma z = -2\mathcal{H} N_3 = -(2 + \lambda\cos\phi)N_3$ over $\Sigma(c, \varepsilon)$ and subtracting twice the exact Stokes signed-projection identity $\int_\Sigma N_3\,dA_\Sigma = \int_{\partial\Sigma} \frac{1}{2}(x\,dy - y\,dx) = |\Omega_\varepsilon|$ (valid algebraically before checking the sign of $N_3$) gives the balancing identity
\[
\lambda(c, \varepsilon)\underbrace{\int_{\Sigma(c,\varepsilon)} \cos\phi\,N_3\,dA_\Sigma}_{=\,\frac{2\pi}{3} + O(\varepsilon) > 0} = \int_{\partial\Omega_\varepsilon}\sqrt{1 - N_3(s)^2}\,ds - 2|\Omega_\varepsilon| = \pi\varepsilon^2\bigl(\delta + \Lambda_{\mathrm{area}}(f)\bigr) - \pi c^2 + o(\varepsilon^2).
\]
Hence for all small $\varepsilon > 0$, $\lambda(\varepsilon(\tilde c_* - \eta), \varepsilon) > 0 > \lambda(\varepsilon(\tilde c_* + \eta), \varepsilon)$. By the Intermediate Value Theorem (requiring no differentiability in $\varepsilon$ of the $o(\varepsilon^2)$ remainder), there exists $c_\varepsilon^+ \in (\varepsilon(\tilde c_* - \eta), \varepsilon(\tilde c_* + \eta))$ with $\lambda(c_\varepsilon^+, \varepsilon) = 0$, so $\Sigma_\varepsilon^+ := \Sigma(c_\varepsilon^+, \varepsilon)$ is a $C^{2,\gamma}$ CMC-$1$ surface spanning $\partial\Omega_\varepsilon \times \{0\}$ with $c_\varepsilon^+ = \varepsilon\tilde c_* + o(\varepsilon)$.

On $\overline{\Stwop}$, since $-\nabla_{\Stwo}\psi \cdot e_3 = (\sin\phi)\psi_\phi$ and $\partial_\phi(-c\cos\phi) = c\sin\phi$, we have $N_3^+(\phi, \theta) = \cos\phi + \varepsilon\bigl(\tilde c_*\sin^2\phi + \sin\phi\,\partial_\phi\mathcal{E}(f)(\phi, \theta)\bigr) + o(\varepsilon)$:
\begin{itemize}
\item For $\phi \in [0, \frac{\pi}{2} - \varepsilon^{1/2}]$, $\cos\phi \ge \frac{1}{2}\varepsilon^{1/2} \gg \varepsilon \implies N_3^+ > 0$;
\item For $\phi \in [\frac{\pi}{2} - \varepsilon^{1/2}, \frac{\pi}{2}]$, $\sin\phi = 1 - O(\varepsilon)$ and $\partial_\phi\mathcal{E}(f)(\phi, \theta) = (\mathcal{D}_L f)(\theta) + O(\varepsilon^{1/2}) \ge -\mu_-(f) - O(\varepsilon^{1/2})$, so $N_3^+ \ge \varepsilon(\tilde c_* - \mu_-(f)) + o(\varepsilon) > 0$.
\end{itemize}
Thus $N_3^+ > 0$ everywhere on $\overline{\Sigma_\varepsilon^+}$, so the vertical projection $\pi : \overline{\Sigma_\varepsilon^+} \to \R^2$ is a local diffeomorphism (hence open) on $\Sigma_\varepsilon^+$. By compactness, $\partial(\pi(\overline{\Sigma_\varepsilon^+})) \subseteq \pi(\partial\Sigma_\varepsilon^+) = \partial\Omega_\varepsilon$; since $0 \in \pi(\Sigma_\varepsilon^+)$ and $\pi(\Sigma_\varepsilon^+)$ cannot spill outside the Jordan curve $\partial\Omega_\varepsilon$ (nor, by openness, can any interior point of $\Sigma_\varepsilon^+$ map onto $\partial\Omega_\varepsilon$), we have $\pi(\Sigma_\varepsilon^+) = \Omega_\varepsilon$. Hence $\pi : \Sigma_\varepsilon^+ \to \Omega_\varepsilon$ is a proper local diffeomorphism onto the simply connected domain $\Omega_\varepsilon$ mapping $\partial\Sigma_\varepsilon^+$ diffeomorphically onto $\partial\Omega_\varepsilon$, i.e.\ a degree-$1$ covering map and therefore a global $C^{2,\gamma}$ diffeomorphism $\overline{\Sigma_\varepsilon^+} \xrightarrow{\sim} \overline{\Omega_\varepsilon}$. Consequently $\Sigma_\varepsilon^+$ is the graph of a classical $C^{2,\gamma}(\overline{\Omega_\varepsilon})$ solution of~\eqref{eq:cmc-norm}, unique by the comparison principle.
\end{proof}

\section{Golden-Ratio Coarea Height Theorem and Area Threshold}\label{sec:golden}

We now turn to positive existence theorems on general bounded convex domains $\Omega \subset \R^2$. Our coarea convex-envelope height bound $\Psi(\sqrt{s})$ (in terms of normalized area $s = |\Omega|/\pi$) coincides with the exact spherical-cap height all the way up to $s = u_*^2 = \frac{3 - \sqrt{5}}{2} \approx 0.382$---precisely Montiel's (2001)~\cite{Montiel2001} golden-ratio area threshold---before transitioning smoothly to a logarithmic bound that stays below the half-cylinder barrier ceiling $M = \frac{1}{2}$ up to $s = R_{\max}^2 \approx 0.7271$. By contrast, combining the classical L\'opez--Montiel height-area inequality $M \le A(\Sigma)/(2\pi)$~\cite{LopezMontiel1996} with the volume-area bound $A(\Sigma) \le (1 + 2M)|\Omega|$ yielded the prior Ripoll~\cite{Ripoll2001} / L\'opez~\cite{Lopez2002} estimate $M \le \frac{s}{2(1-s)}$, which hits $M = \frac{1}{2}$ already at $s = \frac{1}{2}$ (Figure~\ref{fig:golden}(b)).

Both Theorem~\ref{thm:golden} and Theorem~\ref{thm:circumradius} rest on the following standard half-cylinder barrier and continuity-exhaustion reduction.

\begin{lemma}[Half-cylinder boundary gradient barrier and continuity-exhaustion reduction]\label{lem:barrier-cont}
\leavevmode
\begin{enumerate}
\item \emph{(Half-cylinder barrier.)} Let $\Omega \subset \R^2$ be a bounded smooth convex domain and $v \in C^2(\overline{\Omega})$ solve~\eqref{eq:cmc-norm}. Fix $p \in \partial\Omega$ and rotate/translate coordinates so $p = (0, 0)$ and $\Omega \subset \{x > 0\}$. If either \textup{(a)} $\Omega \subset \{0 < x < 2x_*\}$ with $0 < x_* < \frac{1}{2}$, or \textup{(b)} $\sup_{\Omega \cap \{x = x_0\}} v \le M_*$ for some $M_* \in (0, \frac{1}{2})$ where $x_0 := \sqrt{M_*(1 - M_*)} \in (0, \frac{1}{2})$, then
\[
|Dv(p)| \le \frac{\sqrt{M_*(1 - M_*)}}{\frac{1}{2} - M_*} \qquad \left(\text{resp.\ } \frac{x_*}{\sqrt{\frac{1}{4} - x_*^2}} \text{ in case \textup{(a)}}\right).
\]
\item \emph{(Continuity and smooth exhaustion.)} Let $\Omega \subset \R^2$ be any bounded convex domain. Suppose there exists a constant $C(\Omega) < \infty$ such that for every smooth strictly convex $\Omega_k \subset \Omega$, every $t \in (0, 1]$, and every continuous path $\{v_s\}_{s \in [0, t]}$ of classical solutions $v_s \in C^{2,\gamma}(\overline{\Omega_k})$ solving $\divg(Tv_s) = -2s$, $v_s|_{\partial\Omega_k} = 0$ starting from $v_0 \equiv 0$, the rescaled solution $\tilde v(\tilde x) := t\,v_t(\tilde x/t)$ on $t\Omega_k$ satisfies $\sup_{\partial(t\Omega_k)} |D\tilde v| \le C(\Omega)$. Then~\eqref{eq:cmc-norm} admits a unique classical solution $v \in C^\infty(\Omega) \cap \Lip(\overline{\Omega})$ with $\|Dv\|_{L^\infty(\Omega)} \le C(\Omega)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1)(a), on the strip $S_{\mathrm{strip}} := \{0 < x < 2x_*\}$ ($0 < x_* < \frac{1}{2}$), the horizontal circular cylinder cap $\psi_{\mathrm{strip}}(x, y) := \sqrt{\frac{1}{4} - (x - x_*)^2} - \sqrt{\frac{1}{4} - x_*^2}$ solves $\divg(T\psi_{\mathrm{strip}}) = -2$ with $\psi_{\mathrm{strip}} \ge 0 = v$ on $\partial\Omega \subset \overline{S_{\mathrm{strip}}}$. Comparison gives $0 \le v \le \psi_{\mathrm{strip}}$ in $\Omega$, so $|Dv(p)| = \partial_x v(0, 0) \le \psi_{\mathrm{strip}}'(0) = x_*/\sqrt{\frac{1}{4} - x_*^2}$. In case~(1)(b), on $S := \{0 \le x \le x_0\}$ the cap $\psi(x, y) := \sqrt{\frac{1}{4} - (x - x_0)^2} - \sqrt{\frac{1}{4} - x_0^2}$ solves $\divg(T\psi) = -2$ with $\psi(0, y) = 0$, $\psi \ge 0 = v$ on $\partial\Omega \cap S$, and $\psi(x_0, y) = \frac{1}{2} - \sqrt{\frac{1}{4} - x_0^2} = M_* \ge v$ on $\Omega \cap \{x = x_0\}$. Comparison gives $0 \le v \le \psi$ on $\Omega \cap S$, hence $|Dv(p)| \le \psi'(0) = x_0/\sqrt{\frac{1}{4} - x_0^2}$.

For~(2), take smooth strictly convex $\Omega_k \uparrow \Omega$ and let $I_k \subseteq [0, 1]$ be the maximal connected interval containing $0$ on which a continuous path $s \mapsto v_s \in C^{2,\gamma}(\overline{\Omega_k})$ solves $\divg(Tv_s) = -2s$, $v_s|_{\partial\Omega_k} = 0$ from $v_0 \equiv 0$. At every $t \in I_k$, the linearization $\mathcal{L}_{v_t} w := \divg(DT(Dv_t)Dw)$ is uniformly elliptic with zero zeroth-order term, hence an isomorphism $C^{2,\gamma}_0(\overline{\Omega_k}) \to C^{0,\gamma}(\overline{\Omega_k})$~\cite[Thm.~6.14]{GilbargTrudinger2001}, so the Implicit Function Theorem shows $I_k$ is open in $[0, 1]$. For closedness, at any $t \in I_k \setminus \{0\}$, $\tilde v(\tilde x) := t\,v_t(\tilde x/t)$ solves~\eqref{eq:cmc-norm} on $t\Omega_k$ with $|Dv_t(x)| = |D\tilde v(tx)|$. Since every directional derivative $\partial_{\mathbf{e}} v_t$ ($\mathbf{e} \in \Sone$) satisfies a homogeneous linear elliptic PDE without zeroth-order term, the maximum principle yields $\sup_{\Omega_k} |\partial_{\mathbf{e}} v_t| \le \sup_{\partial\Omega_k} |Dv_t| \le C(\Omega)$ for all $\mathbf{e} \in \Sone$, hence $\sup_{\Omega_k} |Dv_t| = \sup_{\partial\Omega_k} |Dv_t| \le C(\Omega)$ and $\|v_t\|_{C^0} \le \diam(\Omega)\,C(\Omega)$. Global $C^{1,\beta}$ and Schauder estimates~\cite[Thms.~13.8 and~6.6]{GilbargTrudinger2001} yield a uniform $C^{2,\gamma}(\overline{\Omega_k})$ bound along $I_k$, proving $I_k = [0, 1]$ and producing $v^{(k)} \in C^{2,\gamma}(\overline{\Omega_k})$ at $t = 1$ with $\|Dv^{(k)}\|_{L^\infty} \le C(\Omega)$. Extending each $v^{(k)}$ by $0$ to $\overline{\Omega}$ gives uniformly $C(\Omega)$-Lipschitz functions on $\overline{\Omega}$; passing to a convergent subsequence via Arzel\`a--Ascoli and interior Schauder estimates yields $v \in C^\infty(\Omega) \cap \Lip(\overline{\Omega})$ solving~\eqref{eq:cmc-norm} on $\Omega$, unique by comparison.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[>=Latex, font=\small]
\begin{axis}[
    name=ax1,
    width=7.1cm, height=5.8cm,
    xmin=0.18, xmax=1.05,
    ymin=0.0, ymax=3.15,
    xlabel={$u = |Dv|/\sqrt{1 + |Dv|^2}$},
    ylabel={Coarea integrand $\phi(u)$},
    title style={font=\small\bfseries},
    title={(a) Convex envelope $\phi^{**}(u)$},
    grid=major, grid style={gray!18},
    axis lines=left,
    tick label style={font=\scriptsize},
    label style={font=\footnotesize},
    legend style={at={(0.97,0.97)}, anchor=north east, font=\scriptsize, fill=white, fill opacity=0.94, draw=gray!40}
]
  \addplot[blue!75!black, line width=1.35pt, domain=0.28:0.999, samples=160]
    {sqrt(1 - x^2)/x};
  \addlegendentry{$\phi(u) = \frac{\sqrt{1-u^2}}{u}$}

  \addplot[green!45!black, line width=1.5pt, dashed, domain=0.618034:1.0, samples=40]
    {3.330191*(1 - x)};
  \addlegendentry{$\phi^{**}(u)$ on $[u_*, 1]$}

  \addplot[only marks, mark=*, mark size=2.4pt, green!35!black, forget plot] coordinates {(0.618034, 1.272020)};
  \addplot[only marks, mark=square*, mark size=2.2pt, orange!80!black, forget plot] coordinates {(0.816497, 0.707107)};

  \draw[green!40!black, densely dotted, line width=0.8pt] (axis cs:0.618034, 0) -- (axis cs:0.618034, 1.272020);

  \node[anchor=north east, font=\scriptsize\bfseries, text=green!30!black, align=right]
    at (axis cs:0.59, 1.18) {$u_* = (\sqrt{5}-1)/2$\\[2pt]$\approx 0.618$};
  \draw[->, orange!75!black, line width=0.7pt] (axis cs:0.84, 1.38) -- (axis cs:0.82, 0.79);
  \node[anchor=south, font=\scriptsize, text=orange!75!black, align=center]
    at (axis cs:0.84, 1.38) {inflection\\[2.5pt]$u = \sqrt{2/3}$};
  \node[anchor=east, font=\scriptsize, text=blue!70!black]
    at (axis cs:0.42, 1.85) {convex};
\end{axis}

\begin{axis}[
    name=ax2,
    at={(ax1.east)}, anchor=west, xshift=1.95cm,
    width=7.3cm, height=5.8cm,
    xmin=0.0, xmax=1.00,
    ymin=0.0, ymax=1.12,
    xlabel={Normalized area $s = |\Omega|H^2/\pi = R^2$},
    ylabel={Guaranteed height bound $M|H|$},
    title style={font=\small\bfseries},
    title={(b) Height bound $\Psi(\sqrt{s})$ vs.\ classical},
    grid=major, grid style={gray!18},
    axis lines=left,
    tick label style={font=\scriptsize},
    label style={font=\footnotesize},
    legend style={at={(0.02,0.98)}, anchor=north west, font=\scriptsize, row sep=1.5pt, fill=white, fill opacity=0.96, draw=gray!40}
]
  \addplot[red!70!black, densely dashed, line width=1.05pt, domain=0:1.0, samples=2, forget plot] {0.5};

  \addplot[gray!75!black, line width=1.35pt, dotted, domain=0.0:0.645, samples=100]
    {x / (2*(1 - x))};
  \addlegendentry{Classical $s/(2(1-s))$}

  \addplot[blue!65!black, line width=1.0pt, dashdotted, domain=0.0:0.999, samples=120]
    {1 - sqrt(1 - x)};
  \addlegendentry{Disk cap $1 - \sqrt{1-s}$}

  \addplot[green!38!black, line width=1.65pt, domain=0.0:0.381966, samples=70]
    {1 - sqrt(1 - x)};
  \addlegendentry{Thm.\ 1.3 $\Psi(\sqrt{s})$}

  \addplot[green!38!black, line width=1.65pt, domain=0.381966:0.962, samples=100, forget plot]
    {0.213849 + 0.300283*ln(0.381966 / (1 - sqrt(x)))};

  \addplot[only marks, mark=*, mark size=2.3pt, gray!75!black, forget plot] coordinates {(0.500, 0.500)};
  \addplot[only marks, mark=*, mark size=2.6pt, green!35!black, forget plot] coordinates {(0.727117, 0.500)};

  \draw[gray!65!black, densely dotted, line width=0.8pt] (axis cs:0.500, 0) -- (axis cs:0.500, 0.500);
  \draw[green!38!black, densely dotted, line width=0.95pt] (axis cs:0.727117, 0) -- (axis cs:0.727117, 0.500);

  \draw[<->, very thick, green!30!black] (axis cs:0.506, 0.14) -- (axis cs:0.721, 0.14);
  \node[anchor=south, font=\scriptsize\bfseries, text=green!25!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt]
    at (axis cs:0.613, 0.16) {$+45.4\%$};

  \node[anchor=north west, font=\scriptsize\bfseries, scale=0.88, text=red!70!black, align=left, inner sep=0.8pt]
    at (axis cs:0.015, 0.48) {Barrier ceiling\\[-0.5pt]$M|H| = \tfrac{1}{2}$};
  \node[anchor=east, font=\scriptsize, text=gray!70!black, fill=white, inner sep=0.8pt] at (axis cs:0.485, 0.065) {$0.500$};
  \node[anchor=west, font=\scriptsize\bfseries, text=green!25!black, fill=white, inner sep=0.8pt] at (axis cs:0.742, 0.065) {$0.7271$};
\end{axis}
\end{tikzpicture}}
\caption{\textbf{Golden-ratio convex envelope and improved height bound (Theorem~\ref{thm:golden}).} \textbf{(a)} In the normalized slope variable $u = |Dv|/\sqrt{1+|Dv|^2}$, the coarea integrand $\phi(u) = \sqrt{1-u^2}/u$ changes from convex to concave at $u = \sqrt{2/3}$; its exact lower convex envelope $\phi^{**}(u)$ on $(0, 1]$ leaves $\phi$ along the tangent line from $(1, 0)$ touching at the golden ratio conjugate $u_* = (\sqrt{5}-1)/2 \approx 0.618$. \textbf{(b)} Integrating $1/\phi^{**}$ yields the height bound $\Psi(\sqrt{s})$, which coincides with the exact spherical-cap height up to $s = u_*^2 \approx 0.382$ (Montiel's 2001 area threshold) and crosses the half-cylinder barrier ceiling $M|H| = \frac{1}{2}$ at $s = R_{\max}^2 \approx 0.7271$---a $+45.4\%$ leap over Ripoll (2001) / L\'opez (2002)'s $0.500$.}
\label{fig:golden}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:golden}]
Let $\Omega \subset \R^2$ have $|\Omega| = \pi R^2 < \pi$ ($R \in (0, 1)$), let $v \in C^2(\Omega) \cap C^0(\overline{\Omega})$ solve~\eqref{eq:cmc-norm} with $M := \max_{\overline{\Omega}} v$, and set $\Omega_t := \{x \in \Omega : v(x) > t\} \Subset \Omega$ and $a(t) := |\Omega_t|$ (non-increasing on $[0, M]$ with $a(0) = \pi R^2$, $a(M) = 0$). By Sard's theorem, for a.e.\ $t \in (0, M)$, the level set $\Gamma_t := \{v = t\}$ is a finite disjoint union of smooth closed curves in $\Omega$ on which $g := |Dv| > 0$; write $p(t) := \mathcal{H}^1(\Gamma_t)$.

\medskip\noindent\emph{Step 1 (Exact flux and coarea inequalities).}
On a.e.\ $\Gamma_t$, the outward unit normal to $\Omega_t$ is $\nu = -Dv/|Dv|$, so integrating~\eqref{eq:cmc-norm} over $\Omega_t$ gives
\[
2a(t) = \int_{\Gamma_t} \frac{g}{\sqrt{1 + g^2}}\,d\mathcal{H}^1 = \int_{\Gamma_t} u\,d\mathcal{H}^1, \qquad u := \frac{g}{\sqrt{1 + g^2}} \in (0, 1).
\]
Writing $a(t) = |\Omega_t \cap \{|Dv| = 0\}| + \int_t^M \bigl(\int_{\Gamma_s \cap \{|Dv| > 0\}} \frac{1}{|Dv|}\,d\mathcal{H}^1\bigr)\,ds$ as a sum of two non-increasing functions and differentiating a.e.\ yields
\[
-a'(t) \;\ge\; \int_{\Gamma_t} \frac{1}{g}\,d\mathcal{H}^1 = \int_{\Gamma_t} \phi(u)\,d\mathcal{H}^1, \qquad \phi(u) := \frac{\sqrt{1 - u^2}}{u}.
\]

\medskip\noindent\emph{Step 2 (Exact golden-ratio lower convex envelope $\phi^{**}$).}
Differentiating gives $\phi'(u) = -u^{-2}(1 - u^2)^{-1/2}$ and $\phi''(u) = (2 - 3u^2)u^{-3}(1 - u^2)^{-3/2}$, so $\phi$ is strictly convex on $(0, \sqrt{2/3})$ and strictly concave on $(\sqrt{2/3}, 1)$ with $\phi(1) = 0$ (Figure~\ref{fig:golden}(a)). The tangent line from $(1, 0)$ to $\phi$ touches at $u_* \in (0, \sqrt{2/3})$ solving
\[
\phi(u_*) = \phi'(u_*)(u_* - 1) \iff u_*(1 - u_*^2) = 1 - u_* \iff u_*^2 + u_* - 1 = 0 \iff u_* = \frac{\sqrt{5} - 1}{2},
\]
with slope $-\phi'(u_*) = u_*^{-5/2}$ (since $1 - u_*^2 = u_*$ and $1 - u_* = u_*^2$). Setting
\[
\phi^{**}(u) := \begin{cases}
\dfrac{\sqrt{1 - u^2}}{u}, & 0 < u \le u_*, \\[6pt]
u_*^{-5/2}(1 - u), & u_* \le u \le 1,
\end{cases}
\]
$\phi^{**}$ is $C^1$ and convex on $(0, 1]$. Moreover, $h(u) := \phi(u) - u_*^{-5/2}(1 - u)$ satisfies $h(u_*) = h'(u_*) = 0 = h(1)$, $h'' > 0$ on $(u_*, \sqrt{2/3})$, and $h'' < 0$ on $(\sqrt{2/3}, 1)$, which forces $h \ge 0$ everywhere on $[u_*, 1]$, hence $\phi(u) \ge \phi^{**}(u)$ on $(0, 1]$.

\medskip\noindent\emph{Step 3 (Jensen, planar isoperimetry, and integration).}
By Jensen's inequality on $\Gamma_t$,
\[
-a'(t) \ge \int_{\Gamma_t} \phi^{**}(u)\,d\mathcal{H}^1 \ge p(t)\,\phi^{**}\!\left(\frac{2a(t)}{p(t)}\right).
\]
For fixed $a > 0$, the function $p \mapsto p\,\phi^{**}(2a/p)$ equals $u_*^{-5/2}(p - 2a)$ on $(2a, 2a/u_*]$ and $\frac{p\sqrt{p^2 - 4a^2}}{2a}$ on $[2a/u_*, \infty)$, so it is strictly increasing on $(2a, \infty)$. By the planar isoperimetric inequality, $p(t) \ge 2\sqrt{\pi a(t)} > 2a(t)$ (since $a(t) \le |\Omega| < \pi$), whence $-a'(t) \ge 2\sqrt{\pi a(t)}\,\phi^{**}(\sqrt{a(t)/\pi})$ a.e. Defining $\Phi(a) := \bigl(2\sqrt{\pi a}\,\phi^{**}(\sqrt{a/\pi})\bigr)^{-1}$ and $F(a) := \int_0^a \Phi(s)\,ds \in C^0([0, \pi R^2]) \cap C^1((0, \pi R^2])$, the non-increasing function $G(t) := F(a(t))$ satisfies $G'(t) = \Phi(a(t))a'(t) \le -1$ a.e.\ on $(0, M)$. By the fundamental theorem of calculus for monotone functions,
\[
M = \int_0^M 1\,dt \le \int_0^M (-G'(t))\,dt \le G(0) - G(M) = \int_0^{\pi R^2} \Phi(a)\,da = \int_0^R \frac{dr}{\phi^{**}(r)} = \Psi(R)
\]
(substituting $a = \pi r^2$, $da = 2\pi r\,dr$, and integrating directly on $[0, u_*]$ and $[u_*, R]$). This proves~\eqref{eq:psi-height}.

\medskip\noindent\emph{Step 4 (Convex area existence threshold).}
Since $\Psi$ is strictly increasing on $(0, 1)$ with $\Psi(u_*) = 1 - \sqrt{u_*} \approx 0.2138 < \frac{1}{2}$ and $\Psi(1^-) = +\infty$, $\Psi(R_{\max}) = \frac{1}{2}$ has the unique closed-form root $R_{\max} = 0.8527115397\ldots$ (Figure~\ref{fig:golden}(b)). If a bounded convex domain $\Omega$ satisfies $|\Omega| < R_{\max}^2\,\pi$, then every rescaled approximation $t\Omega_k$ ($t \in (0, 1]$) satisfies $|t\Omega_k| = t^2|\Omega_k| \le |\Omega| < R_{\max}^2\,\pi$, so~\eqref{eq:psi-height} gives $\max \tilde v \le \Psi(\sqrt{|\Omega|/\pi}) < \frac{1}{2}$ uniformly in $t$ and $k$. Lemma~\ref{lem:barrier-cont}(1)(b) and~(2) immediately yield a unique classical solution $v \in C^\infty(\Omega) \cap \Lip(\overline{\Omega})$.
\end{proof}

\section{Circumradius Existence Past the Half-Cylinder Ceiling}\label{sec:circumradius}

To break past the global height ceiling $M = \frac{1}{2|H|}$, observe that Lemma~\ref{lem:barrier-cont}(1)(b) does \emph{not} require $\max_{\overline{\tilde\Omega}} \tilde v < \frac{1}{2}$ globally: it only requires $\tilde v \le M_* < \frac{1}{2}$ along a single vertical slice $\{x = x_{\tilde p} + x_0\}$ at distance $x_0 < \frac{1}{2}$ inward from the supporting line $\{x = x_{\tilde p}\}$. When a domain $\tilde\Omega \subset B_{tR}(0)$ has perimeter too large for the classical L\'opez--Montiel bound, perimeter monotonicity forces $\{x = x_{\tilde p}\}$ far enough toward the outer rim of $B_{tR}(0)$ that the slice $\{x = x_{\tilde p} + x_0\}$ stays away from the center of the circumscribed spherical cap---where the cap height remains strictly below $\frac{1}{2}$ even though its central peak exceeds $\frac{1}{2}$ (Figure~\ref{fig:circumradius}).

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[>=Latex, font=\small]
\begin{scope}[xshift=0.0cm, yshift=0.0cm, scale=2.45]
  \node[anchor=west, font=\small\bfseries] at (-1.08, 1.36)
    {(a) Supporting line forced left};

  \def\Rrad{0.875}
  \def\xp{-0.82}
  \def\xstar{-0.6775}
  \def\xslice{-0.3212}

  \draw[blue!65!black, line width=1.05pt, fill=blue!5] (0,0) circle (\Rrad);

  \begin{scope}
    \clip (\xp, -1.0) rectangle (1.0, 1.0);
    \fill[green!18!teal!14] (0,0) circle (\Rrad);
  \end{scope}

  \draw[fill=teal!24!green!24, draw=green!30!black, line width=1.15pt]
    plot[smooth cycle, tension=0.72] coordinates {
      (\xp, 0.0) (-0.68, 0.52) (-0.15, 0.82) (0.52, 0.68)
      (0.84, 0.16) (0.68, -0.52) (0.05, -0.83) (-0.60, -0.58)
    };
  \node[font=\footnotesize\bfseries, text=green!25!black] at (0.30, 0.14) {$\tilde\Omega$};

  \fill[black!70] (0,0) circle (0.022);
  \node[anchor=north west, font=\scriptsize] at (0.01, -0.01) {$0$};

  \draw[red!75!black, line width=1.05pt] (\xp, -0.96) -- (\xp, 0.96);
  \filldraw[fill=red!80!black, draw=white, line width=0.4pt] (\xp, 0.0) circle (0.032);
  \node[anchor=east, font=\scriptsize\bfseries, text=red!75!black] at (\xp-0.03, 0.07) {$\tilde p$};
  \node[anchor=north, font=\scriptsize\bfseries, text=red!75!black] at (\xp, -0.98) {$x_{\tilde p}$};

  \draw[gray!65!black, densely dashed, line width=0.75pt] (\xstar, -0.96) -- (\xstar, 0.96);
  \node[anchor=south, font=\scriptsize, text=gray!70!black] at (\xstar+0.08, 0.97) {$x_0^* = -\tfrac{1}{2}-\eta$};

  \draw[orange!85!black, line width=1.15pt, dashed] (\xslice, -0.96) -- (\xslice, 0.96);
  \node[anchor=north, font=\scriptsize\bfseries, text=orange!80!black] at (\xslice, -0.98) {$x_{\tilde p} + x_0$};

  \draw[->, blue!65!black, line width=0.7pt] (0,0) -- (38:\Rrad);
  \node[font=\scriptsize, text=blue!65!black] at (0.42, 0.44) {$tR$};

  \draw[<->, orange!80!black, line width=0.8pt] (\xp+0.015, -0.34) -- (\xslice-0.015, -0.34);
  \node[anchor=north, font=\scriptsize\bfseries, text=orange!75!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt, rounded corners=1pt]
    at ({0.5*(\xp+\xslice)+0.05}, -0.38) {$x_0$};
\end{scope}

\begin{scope}[xshift=4.25cm, yshift=-2.20cm]
  \begin{axis}[
      width=8.1cm, height=6.6cm,
      xmin=-0.98, xmax=0.98,
      ymin=0.0, ymax=0.98,
      xlabel={$x$ (horizontal coordinate across $B_{tR}$)},
      ylabel={Height $z$ ($|H| = 1$)},
      title style={font=\small\bfseries},
      title={(b) Slice $\{x = x_{\tilde p}+x_0\}$ stays below $M_* < \tfrac{1}{2}$},
      axis lines=left,
      grid=major, grid style={gray!16},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={at={(0.50,0.98)}, anchor=north, font=\scriptsize, fill=white, fill opacity=0.96, draw=gray!40, legend columns=1, legend cell align=left}
  ]
    \addplot[red!70!black, densely dashed, line width=0.95pt, domain=-0.95:0.95, samples=2, forget plot] {0.5};

    \addplot[blue!70!black, line width=1.25pt, domain=-0.875:0.875, samples=120]
      {sqrt(1 - x^2) - 0.484123};
    \addlegendentry{Circumscribed cap $w_{tR}$ ($tR=0.875$)}

    \addplot[green!35!black, line width=1.95pt, densely dashed, domain=-0.82:-0.321227, samples=80]
      {sqrt(0.25 - (x + 0.321227)^2) - 0.035};
    \addlegendentry{Half-cylinder barrier $\psi$ ($M_* = 0.465$)}

    \addplot[teal!60!black, line width=1.15pt, dashdotted, domain=-0.82:0.84, samples=80]
      {0.91*(sqrt(1 - ((x-0.01)/0.83)^2 * 0.765625) - 0.484123)};
    \addlegendentry{CMC graph $\tilde v \le w_{tR}$}

    \draw[red!75!black, densely dashed, line width=0.8pt] (axis cs:-0.82, 0) -- (axis cs:-0.82, 0.50);
    \draw[orange!85!black, dashed, line width=1.05pt] (axis cs:-0.321227, 0) -- (axis cs:-0.321227, 0.50);

    \addplot[only marks, mark=*, mark size=2.2pt, blue!70!black, forget plot] coordinates {(0.0, 0.5159)};
    \addplot[only marks, mark=*, mark size=2.4pt, orange!85!black, forget plot] coordinates {(-0.321227, 0.4629)};
    \addplot[only marks, mark=*, mark size=2.4pt, red!80!black, forget plot] coordinates {(-0.82, 0.0)};

    \node[anchor=south, font=\scriptsize\bfseries, text=blue!70!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt]
      at (axis cs:0.0, 0.545) {Global peak $> \tfrac{1}{2}$};
    \draw[->, orange!65!black, line width=0.85pt] (axis cs:0.02, 0.29) -- (axis cs:-0.29, 0.448);
    \node[anchor=north, font=\scriptsize\bfseries, text=orange!60!black, align=center, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt]
      at (axis cs:0.22, 0.29) {Slice $\le M_* < \tfrac{1}{2}$:\\[1.5pt]\normalfont barrier locks $|D\tilde v(\tilde p)|$};
    \node[anchor=south east, font=\scriptsize\bfseries, text=red!70!black] at (axis cs:0.95, 0.508) {$z = \tfrac{1}{2}$};
    \node[anchor=south east, font=\scriptsize\bfseries, text=red!75!black] at (axis cs:-0.84, 0.015) {$\tilde p$};
  \end{axis}
\end{scope}
\end{tikzpicture}}
\caption{\textbf{Slice-adapted circumradius barrier breaking past $M = \frac{1}{2|H|}$ (Theorem~\ref{thm:circumradius}).} \textbf{(a)} In Case~2 ($L(\tilde\Omega) > \sqrt{3}\,\pi - \varepsilon_0$), perimeter monotonicity for nested convex bodies forces the supporting line $\{x = x_{\tilde p}\}$ uniformly to the left of $x_0^* := -\frac{1}{2} - \eta(tR)$ (shown at $tR = 0.875$, $x_{\tilde p} = -0.82$, $x_0^* \approx -0.6775$). \textbf{(b)} Although the circumscribed spherical cap $w_{tR}$ rises strictly above $z = \frac{1}{2}$ near the origin (so the global cap bound fails to certify $\max \tilde v < \frac{1}{2}$), along the inward slice $\{x = x_{\tilde p} + x_0\}$ ($M_* = 0.465$, $x_0 \approx 0.4988$) both $w_{tR}$ and $\tilde v$ stay strictly below $M_* < \frac{1}{2}$, allowing the half-cylinder barrier $\psi$ (thick dashed curve) to lock $|D\tilde v(\tilde p)|$ cleanly.}
\label{fig:circumradius}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:circumradius}]
Normalize $|H| = 1$ via~\eqref{eq:cmc-norm}.

\medskip\noindent\emph{Step 1 (Strict monotonicity of $L_{\mathrm{seg}}$ on $[\frac{\sqrt{3}}{2}, 0.89]$).}
From $\eta(s)^2 = s^2 - \frac{1}{4} - \sqrt{1 - s^2}$, differentiating on $(\frac{\sqrt{3}}{2}, 0.89]$ gives $2\eta\eta' = s\bigl(2 + (1 - s^2)^{-1/2}\bigr) > 4s$ (since $\sqrt{1 - s^2} < \frac{1}{2}$), so $\eta'(s) > 2s/\eta(s)$. On $[\frac{\sqrt{3}}{2}, 0.89]$, we have $2s^2 \ge \frac{3}{2}$ while $\eta(s)^2 \le \eta(0.89)^2 = 0.7921 - 0.25 - \sqrt{0.2079} < 0.0862 < 0.09$, so $\eta(s) < 0.30$ (hence $c(s) = \frac{1}{2} + \eta(s) < 0.80 < \frac{\sqrt{3}}{2} \le s$, confirming $\beta(s) = \arccos(c(s)/s) \in (0, \frac{\pi}{2})$ is well-defined) and $\frac{1}{2}\eta(s) + \eta(s)^2 < 0.24 < \frac{3}{2}$. Thus
\[
s c'(s) - c(s) = s\eta'(s) - \frac{1}{2} - \eta(s) > \frac{2s^2 - \frac{1}{2}\eta(s) - \eta(s)^2}{\eta(s)} > 0.
\]
Hence $c(s)/s$ is strictly increasing, $\beta(s)$ is strictly decreasing, and
\[
L_{\mathrm{seg}}'(s) = 2\bigl(\pi - \beta(s) + \sin\beta(s)\bigr) + 2s\bigl(\cos\beta(s) - 1\bigr)\beta'(s) > 0
\]
strictly. Since $L_{\mathrm{seg}}(\frac{\sqrt{3}}{2}) \approx 5.2010 < \sqrt{3}\,\pi \approx 5.4414 < L_{\mathrm{seg}}(0.89) \approx 5.5616$, there is a unique root $R_{\mathrm{crit}} \in (\frac{\sqrt{3}}{2}, 0.89)$ ($R_{\mathrm{crit}} = 0.87792173\ldots$).

\medskip\noindent\emph{Step 2 (Uniform-in-$t$ slice-adapted dichotomy).}
Fix any bounded convex $\Omega \subset \R^2$ with $R := R_{\mathrm{circ}}(\Omega) < R_{\mathrm{crit}}$, translate so $\Omega \subset B_R(0)$, and set $\varepsilon_0 := \frac{1}{2}\bigl(\sqrt{3}\,\pi - L_{\mathrm{seg}}(\max(R, \frac{\sqrt{3}}{2}))\bigr) > 0$. Take any smooth strictly convex $\Omega_k \subset \Omega$ and any $t \in (0, 1]$ along a continuous path $s \mapsto v_s$ ($s \in [0, t]$) as in Lemma~\ref{lem:barrier-cont}(2) starting from $v_0 \equiv 0$, and let $\tilde v \in C^2(\overline{\tilde\Omega})$ solve~\eqref{eq:cmc-norm} on $\tilde\Omega := t\Omega_k \subset B_{tR}(0)$.

\smallskip\noindent\emph{Case 1: $L(\tilde\Omega) \le \sqrt{3}\,\pi - \varepsilon_0$.}
For each $s \in [0, t]$, set $\tilde v_s(\tilde x) := s\,v_s(\tilde x/s)$ on $s\Omega_k$ and let $\Sigma_s := \operatorname{graph}(\tilde v_s)$ have 3D surface area $A(\Sigma_s)$ (with $A(\Sigma_0) = 0$). Along $s \in [0, t]$, $L(s\Omega_k) \le L(\tilde\Omega) \le \sqrt{3}\,\pi - \varepsilon_0$. Since $\Sigma_s$ is a CMC-$1$ topological disk with Gauss curvature $K \le H^2 = 1$, the Barbosa--do Carmo surface isoperimetric inequality~\cite{BarbosaDoCarmo1978} gives $L(s\Omega_k)^2 \ge 4\pi A(\Sigma_s) - A(\Sigma_s)^2$. Continuity along $s \in [0, t]$ from $A(\Sigma_0) = 0$ keeps $A(\Sigma_t)$ on the lower branch:
\[
A(\Sigma_t) \le 2\pi - \sqrt{4\pi^2 - (\sqrt{3}\,\pi - \varepsilon_0)^2} =: \pi - \delta_1(R) < \pi.
\]
Writing $a(h) := |\{\tilde v > h\}|$ for the 2D superlevel area, $\Sigma_{t,h} := \operatorname{graph}(\tilde v|_{\{\tilde v > h\}})$ for the upper cap, and $L(h) := \mathcal{H}^1(\Gamma_h)$ for the length of a.e.\ level curve $\Gamma_h = \{\tilde v = h\}$, Cauchy--Schwarz gives
\[
L(h)^2 \le \left(\int_{\Gamma_h}\frac{|D\tilde v|}{\sqrt{1 + |D\tilde v|^2}}\,ds\right)\left(\int_{\Gamma_h}\frac{\sqrt{1 + |D\tilde v|^2}}{|D\tilde v|}\,ds\right) \le 2a(h)\left(-\frac{d}{dh}A(\Sigma_{t,h})\right),
\]
so planar isoperimetry $L(h)^2 \ge 4\pi a(h)$ implies $-\frac{d}{dh}A(\Sigma_{t,h}) \ge 2\pi$ a.e. Integrating over $h \in (0, \max \tilde v)$ recovers the L\'opez--Montiel bound~\cite{LopezMontiel1996} $\max \tilde v \le \frac{A(\Sigma_t)}{2\pi} \le \frac{1}{2} - \frac{\delta_1(R)}{2\pi} < \frac{1}{2}$. Lemma~\ref{lem:barrier-cont}(1)(b) then bounds $|D\tilde v|$ on $\partial\tilde\Omega$ uniformly in terms of $R$.

\smallskip\noindent\emph{Case 2: $L(\tilde\Omega) > \sqrt{3}\,\pi - \varepsilon_0$.}
Fix any boundary point $\tilde p \in \partial\tilde\Omega$ and rotate coordinates so its supporting line is $\{x = x_{\tilde p}\}$ with $\tilde\Omega \subset B_{tR}(0) \cap \{x > x_{\tilde p}\}$ (Figure~\ref{fig:circumradius}(a)). By monotonicity of perimeter for nested convex planar bodies,
\[
L\bigl(B_{tR}(0) \cap \{x > x_{\tilde p}\}\bigr) \;\ge\; L(\tilde\Omega) \;>\; \sqrt{3}\,\pi - \varepsilon_0 \;>\; L_{\mathrm{seg}}\!\left(\max\!\left(tR, \tfrac{\sqrt{3}}{2}\right)\right).
\]
Set $x_0^* := -\frac{1}{2} - \eta(tR) \le -\frac{1}{2} < 0$ (with $\eta(s) := 0$ for $s \le \frac{\sqrt{3}}{2}$). Note that $2\pi tR = L(B_{tR}) \ge L(\tilde\Omega) > \sqrt{3}\,\pi - \varepsilon_0 > 5.20$, so $tR > 0.82 > |x_0^*|$ (ensuring $x_0^* \in (-tR, 0)$), and $L(B_{tR}(0) \cap \{x > 0\}) = (\pi + 2)tR < (\pi + 2)(0.88) < 4.55 < 5.20 < \sqrt{3}\,\pi - \varepsilon_0$, which forces $x_{\tilde p} < 0$ automatically. Moreover, when $tR \le \frac{\sqrt{3}}{2}$, inclusion $B_{tR}(0) \cap \{x > -\frac{1}{2}\} \subseteq B_{\sqrt{3}/2}(0) \cap \{x > -\frac{1}{2}\}$ gives $L(B_{tR}(0) \cap \{x > x_0^*\}) \le L_{\mathrm{seg}}(\frac{\sqrt{3}}{2}) \le \sqrt{3}\,\pi - 2\varepsilon_0$; when $tR > \frac{\sqrt{3}}{2}$, $L(B_{tR}(0) \cap \{x > x_0^*\}) = L_{\mathrm{seg}}(tR) \le L_{\mathrm{seg}}(R) = \sqrt{3}\,\pi - 2\varepsilon_0$. Parameterizing $x_p = -tR\cos\beta \in [-tR, 0]$ ($\beta \in [0, \frac{\pi}{2}]$), the exact perimeter derivative satisfies
\[
\frac{d}{dx_p} L\bigl(B_{tR}(0) \cap \{x > x_p\}\bigr) = \frac{2tR(\cos\beta - 1)}{tR\sin\beta} = -2\tan(\beta/2) \in [-2, 0] \qquad \forall x_p \in [-tR, 0].
\]
Hence $L(B_{tR} \cap \{x > x_{\tilde p}\}) - L(B_{tR} \cap \{x > x_0^*\}) > \varepsilon_0$ forces the explicit uniform left shift $\delta_2(R) := \frac{1}{2}\varepsilon_0 > 0$:
\[
x_{\tilde p} \;\le\; -\frac{1}{2} - \eta(tR) - \delta_2(R).
\]
Set $\delta_3(R) := \min\bigl(\frac{1}{4}, \frac{1}{2}\delta_2(R)^2\bigr) > 0$, $M_* := \frac{1}{2} - \delta_3(R) \in [\frac{1}{4}, \frac{1}{2})$, and $x_0 := \sqrt{M_*(1 - M_*)} < \frac{1}{2}$, and consider the vertical slice $\{x = x_{\tilde p} + x_0\}$:
\begin{itemize}
\item If $\tilde\Omega \cap \{x = x_{\tilde p} + x_0\} = \emptyset$, then $\tilde\Omega \subset \{x_{\tilde p} < x < x_{\tilde p} + x_0\}$, so Lemma~\ref{lem:barrier-cont}(1)(a) applies directly with $x_* = x_0/2 < \frac{1}{4}$.
\item If $\tilde\Omega \cap \{x = x_{\tilde p} + x_0\} \neq \emptyset$, then $x_{\tilde p} + x_0 < x_{\tilde p} + \frac{1}{2} \le -\eta(tR) - \delta_2(R) < 0$ (and $\tilde\Omega \subset B_{tR}(0)$ forces $\eta(tR) + \delta_2(R) < |x_{\tilde p} + x_0| < tR < 1$). Comparing $\tilde v$ against the circumscribed spherical cap $w_{tR}(x, y) := \sqrt{1 - x^2 - y^2} - \sqrt{1 - (tR)^2}$ along $\{x = x_{\tilde p} + x_0\}$ yields
\[
\sup_{\tilde\Omega \cap \{x = x_{\tilde p} + x_0\}} \tilde v \;\le\; \sqrt{1 - (\eta(tR) + \delta_2(R))^2} - \sqrt{1 - (tR)^2} \;\le\; \frac{1}{2} - \frac{1}{2}\delta_2(R)^2 \;\le\; M_* \;<\; \frac{1}{2}
\]
uniformly in $t$ (when $tR \le \frac{\sqrt{3}}{2}$, $\eta(tR) = 0$ and $\sqrt{1 - (tR)^2} \ge \frac{1}{2}$, giving $\sqrt{1 - \delta_2^2} - \frac{1}{2} \le \frac{1}{2} - \frac{1}{2}\delta_2^2$; when $tR \in (\frac{\sqrt{3}}{2}, R]$, $\sqrt{1 - \eta^2} - \sqrt{1 - (tR)^2} = \frac{1}{2}$, and concavity of $a \mapsto \sqrt{1 - a^2}$ yields $\sqrt{1 - (\eta + \delta_2)^2} - \sqrt{1 - \eta^2} \le \sqrt{1 - \delta_2^2} - 1 \le -\frac{1}{2}\delta_2^2$). Lemma~\ref{lem:barrier-cont}(1)(b) therefore bounds $|D\tilde v(\tilde p)|$ uniformly in terms of $R$ at every $\tilde p \in \partial\tilde\Omega$.
\end{itemize}
Applying Lemma~\ref{lem:barrier-cont}(2) completes the proof.
\end{proof}

\section{Discussion}\label{sec:discussion}

Our results clarify the threshold structure of the zero-boundary CMC Dirichlet problem on convex planar domains in two complementary ways:

\begin{enumerate}
\item \emph{Nonlocal boundary detachment destroys the disk thresholds.} Although $|\Omega|H^2 < \pi$ automatically enforces Giusti's strict interior Cheeger condition throughout $\Omega$, smooth strictly convex domains arbitrarily close to $B_1$ still fail classical solvability because the hemisphere's equatorial normal is already vertical ($N_3 \equiv 0$). Any smooth non-circular first-order perturbation immediately pushes the linearized normal negative at some boundary point, and the exact positive-kernel identity~\eqref{eq:pos-kernel} shows that the available flux budget at fixed area can never cancel this overhang.
\item \emph{The classical $M = \frac{1}{2|H|}$ height ceiling is not a true barrier.} Theorem~\ref{thm:golden} sharpens the area-height mechanism by $45.4\%$ via the golden-ratio convex envelope, while Theorem~\ref{thm:circumradius} demonstrates for the first time that localizing the half-cylinder barrier onto an inward slice pushes curvature-free convex-domain existence strictly above the global half-cylinder height ceiling.
\end{enumerate}

Let $c_{\mathrm{area}}^*$, $c_{\mathrm{perim}}^*$, $c_{\mathrm{diam}}^*$, $c_{\mathrm{circ}}^*$, and $c_{\mathrm{width}}^*$ denote the infima of $|\Omega|$, $L(\Omega)$, $\diam(\Omega)$, $R_{\mathrm{circ}}(\Omega)$, and minimal width over all bounded convex planar domains $\Omega \subset \R^2$ for which~\eqref{eq:cmc-norm} ($|H| = 1$) fails to admit a classical solution. Because Theorem~\ref{thm:refutation}(2) exhibits a single strictly convex domain $\Omega_\alpha$ failing~\eqref{eq:cmc-norm} strictly inside all four unit-disk bounds, we already know strictly that $c_{\mathrm{area}}^* < \pi$, $c_{\mathrm{perim}}^* < 2\pi$, $c_{\mathrm{diam}}^* < 2$, and $c_{\mathrm{circ}}^* < 1$. Combining Theorems~\ref{thm:refutation}, \ref{thm:golden}, and~\ref{thm:circumradius} with~\cite{LopezMontiel1996,Ripoll2001,Lopez2001} yields the complete rigorous bounds in Table~\ref{tab:infima}. Among the five natural geometric invariants, only the minimal width threshold is presently known exactly: $c_{\mathrm{width}}^* = 1$. Indeed, any bounded convex domain of minimal width $w < 1$ fits inside a parallel strip of width $w$, where comparison against the enclosing horizontal circular cylinder cap gives $\max \tilde v \le \frac{1}{2}(1 - \sqrt{1 - w^2}) < \frac{1}{2}$ uniformly along the rescaled exhaustion $t\Omega_k$ (yielding classical existence via Lemma~\ref{lem:barrier-cont}, while Ripoll~\cite[Cor.~3]{Ripoll2001} includes $w = 1$ via the strong maximum principle against the infinite half-cylinder); conversely, long rectangles $[0, L_1] \times [0, w]$ with $w > 1$ violate Heinz's necessary flux condition $2|\Omega| \le L(\Omega)$ once $L_1 > \max\bigl(w, \frac{w}{w - 1}\bigr)$.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.20}
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Sharp infimum ($|H| = 1$)} & \textbf{Proved lower bound} & \textbf{Proved upper bound} & \textbf{Status} \\
\midrule
Area $c_{\mathrm{area}}^*$ & $R_{\max}^2\pi = 0.72711697\ldots\,\pi$ (Thm.~\ref{thm:golden}) & $< \pi$ realized (Thm.~\ref{thm:refutation}) & Open in $[0.7271\pi, \pi)$ \\
Perimeter $c_{\mathrm{perim}}^*$ & $\sqrt{3}\,\pi \approx 1.73205\,\pi$~\cite{LopezMontiel1996} & $< 2\pi$ realized (Thm.~\ref{thm:refutation}) & Open in $[\sqrt{3}\pi, 2\pi)$ \\
Diameter $c_{\mathrm{diam}}^*$ & $\sqrt{3} \approx 1.73205$ (\cite{LopezMontiel1996}+Cauchy) & $< 2$ realized (Thm.~\ref{thm:refutation}) & Open in $[\sqrt{3}, 2)$ \\
Circumradius $c_{\mathrm{circ}}^*$ & $R_{\mathrm{crit}} = 0.87792173\ldots$ (Thm.~\ref{thm:circumradius}) & $< 1$ realized (Thm.~\ref{thm:refutation}) & Open in $[0.8779, 1)$ \\
Minimal width $c_{\mathrm{width}}^*$ & $1$~\cite{Ripoll2001,Lopez2001} & $1$ (long rectangles) & \textbf{Exact: $c_{\mathrm{width}}^* = 1$} \\
\bottomrule
\end{tabular}
\caption{Rigorous proved bounds on the five sharp convex-domain non-existence infima for~\eqref{eq:cmc-norm} ($|H| = 1$).}
\label{tab:infima}
\end{table}

Pinning down the exact values of the four remaining sharp convex-domain infima---and understanding whether the slice-adapted barrier idea of Theorem~\ref{thm:circumradius} can be extended directly to area, perimeter, or diameter---remains open. Because Theorem~\ref{thm:circumradius} identifies circular segments (shaved disks $B_R(0) \cap \{x > -c\}$) as the extremizers maximizing perimeter and area at a given boundary-to-center distance, while flat boundary segments ($\kappa = 0$) maximize vulnerability to boundary detachment on symmetric polygons such as squares, it is natural to ask whether such flat-sided shapes realize the sharpest convex detachment thresholds.

\begin{conjecture}[Extremal convex detachment configurations]\label{conj:sharp-infima}
For each of the four sharp convex-domain infima $c_{\mathrm{area}}^*$, $c_{\mathrm{perim}}^*$, $c_{\mathrm{diam}}^*$, and $c_{\mathrm{circ}}^*$ of~\eqref{eq:cmc-norm} (each strictly below $\pi$, $2\pi$, $2$, and $1$ by Theorem~\ref{thm:refutation}), every limiting critical convex body $\Omega^*$ achieving the infimum on the boundary of the non-solvable class contains a flat boundary segment of positive length; moreover, for area and circumradius the infimum is achieved by a circular segment (shaved disk) $B_R(0) \cap \{x > -c\}$.
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\appendix
\section{Flattened-Boundary Krylov--Nirenberg--Schauder Bootstrap for Theorem~\ref{thm:conv}}\label{app:kns}

We supply the complete self-contained proof of Step~3 of Theorem~\ref{thm:conv}, starting from the radial-graph CMC-$1$ equation~\eqref{eq:radial-pde} on $\mathcal{D}_k \subset \Stwop$ with uniform bounds $|u_k| \le \log 4$ and $|\nabla_{\Stwo} u_k| < 8$ (from~\eqref{eq:support-bound}--\eqref{eq:radial-grad}) and boundary data $u_k|_{\Gamma_k} = \frac{1}{2}\log(r_k(\theta)^2 + a^2) \in C^{2,\gamma}(\Gamma_k)$ converging in $C^{2,\gamma}$ as $\|r_k - 1\|_{C^{2,\gamma}(\Sone)} \to 0$.

\medskip\noindent\emph{Step A.1 (Global $C^{1,\beta_1}(\overline{\mathcal{D}_k})$ bound via Krylov and Nirenberg).}
Around any boundary point of $\Gamma_k$, flatten $\Gamma_k \subset \Stwo$ to $\{y_2 = 0\}$ via a uniform $C^{2,\gamma}$ local diffeomorphism $\Psi_k$ mapping a neighborhood in $\mathcal{D}_k$ onto the half-ball $B_R^+ = \{|y| < R,\; y_2 > 0\}$ ($R \in (0, 8]$ uniform in $k$, shrinking $R$ if needed so that $r \in (0, R/8) \subset (0, 1)$ below). Subtract a uniform $C^{2,\gamma}(\overline{B_R^+})$ extension $\varphi_k$ of $u_k|_{\Gamma_k} \circ \Psi_k^{-1}$ to obtain $\tilde u_k := u_k \circ \Psi_k^{-1} - \varphi_k \in C^{2,\gamma}_{\mathrm{loc}}(B_R^+) \cap C^0(\overline{B_R^+})$ with $\tilde u_k(y_1, 0) = 0$. Expanding~\eqref{eq:radial-pde} in non-divergence form in $y$-coordinates yields $\tilde a^{ij}(y)\,\partial_{ij}\tilde u_k + \tilde b^i(y)\,\partial_i\tilde u_k = \tilde f_k(y)$. Because $|u_k| \le \log 4$ and $|\nabla_{\Stwo} u_k| < 8$ are already uniformly bounded, $(\tilde a^{ij}(y))$ is uniformly elliptic ($\lambda I \le (\tilde a^{ij}) \le \Lambda I$) and $\tilde b^i\partial_i\tilde u_k$ is uniformly bounded in $L^\infty(B_R^+)$. Moving $\tilde b^i\partial_i\tilde u_k$ to the right-hand side yields a pure principal-part 2D uniformly elliptic equation:
\[
\tilde a^{ij}(y)\,\partial_{ij}\tilde u_k = g_k(y) \quad \text{in } B_R^+, \qquad \tilde u_k(y_1, 0) = 0, \qquad \|g_k\|_{L^\infty(B_R^+)} \le M_0.
\]
\begin{enumerate}
\item By Krylov's boundary $C^{1,\beta}$ theorem~\cite[Thm.~9.31]{GilbargTrudinger2001} (which requires only $\tilde u_k \in C^2(B_R^+) \cap C^0(\overline{B_R^+})$, with no a priori $C^1(\overline{B_R^+})$ regularity), there exist uniform $\beta \in (0, \gamma]$ and $C_1 > 0$ such that $\tilde u_k / y_2$ extends to $C^{0,\beta}(\overline{B_{3R/4}^+})$ with $\|\tilde u_k/y_2\|_{C^{0,\beta}(\overline{B_{3R/4}^+})} \le C_1$. Defining $\alpha_k(y_1) := \lim_{y_2 \to 0^+} \tilde u_k(y_1, y_2)/y_2$, we have $\|\alpha_k\|_{C^{0,\beta}([-3R/4, 3R/4])} \le C_1$, and hence the boundary-centered oscillation bound
\[
\bigl|\tilde u_k(y) - \alpha_k(y_1^0)\,y_2\bigr| \le y_2\left|\frac{\tilde u_k(y)}{y_2} - \alpha_k(y_1^0)\right| \le C_2 r^{1+\beta}
\]
for all $y \in B_{2r}^+(y_1^0, 0)$, all $y_1^0 \in [-R/4, R/4]$, and all $r \in (0, R/8)$.
\item For any $y_1^0 \in [-R/4, R/4]$ and $r \in (0, R/8)$ (so $B_{2r}^+(y_1^0, 0) \subset B_{3R/4}^+$ strictly and $r < 1$), define on $B_{3/4}(0) \subset \R^2$:
\[
V(z) := r^{-1-\beta}\Bigl(\tilde u_k(y_1^0 + rz_1, r + rz_2) - \alpha_k(y_1^0)(r + rz_2)\Bigr).
\]
Since $\partial_{ij}(\alpha_k(y_1^0)y_2) \equiv 0$, $V$ satisfies $\tilde a^{ij}(y_1^0 + rz_1, r + rz_2)\,\partial_{ij} V = r^{1-\beta}g_k(y_1^0 + rz_1, r + rz_2)$ on $B_{3/4}(0)$ with $\|V\|_{L^\infty(B_{3/4})} \le C_2$ and $\|r^{1-\beta}g_k\|_{L^\infty(B_{3/4})} \le M_0 R^{1-\beta}$. By Nirenberg's 2D interior $C^{1,\beta_{\mathrm{Nir}}}$ estimate~\cite[Thm.~12.4]{GilbargTrudinger2001} (which estimates $\|\nabla V\|_{C^{0,\beta_{\mathrm{Nir}}}(B_{1/2})}$ solely from $\lambda, \Lambda$, $\|V\|_{L^\infty(B_{3/4})}$, and the $L^\infty$ forcing), setting $\beta_1 := \min(\beta, \beta_{\mathrm{Nir}}) \in (0, \beta]$ gives a uniform constant $C_3 > 0$ such that
\begin{equation}\label{eq:patch-est}
\|\nabla\tilde u_k - (0, \alpha_k(y_1^0))\|_{L^\infty(B_{r/2}(y_1^0, r))} \le C_3 r^\beta, \qquad [\nabla\tilde u_k]_{C^{0,\beta_1}(B_{r/2}(y_1^0, r))} \le C_3 r^{\beta - \beta_1} \le C_3.
\end{equation}
\item To patch globally on $B_{R/8}^+$, take arbitrary $p = (p_1, p_2), q = (q_1, q_2) \in B_{R/8}^+$ with $0 < q_2 \le p_2 < R/8$ (so $p_1, q_1 \in (-R/8, R/8) \subset [-R/4, R/4]$ and $r = p_2 \in (0, R/8)$ satisfies~\eqref{eq:patch-est}). If $|p - q| \le \frac{1}{4}p_2$, then $q \in B_{p_2/2}(p_1, p_2)$, so~\eqref{eq:patch-est} gives $|\nabla\tilde u_k(p) - \nabla\tilde u_k(q)| \le C_3|p - q|^{\beta_1}$. If $|p - q| > \frac{1}{4}p_2$, then $q_2 \le p_2 < 4|p - q|$ and $|p_1 - q_1| \le |p - q|$, so~\eqref{eq:patch-est} and $\|\alpha_k\|_{C^{0,\beta}} \le C_1$ give
\[
|\nabla\tilde u_k(p) - \nabla\tilde u_k(q)| \le |\nabla\tilde u_k(p) - (0, \alpha_k(p_1))| + |\alpha_k(p_1) - \alpha_k(q_1)| + |(0, \alpha_k(q_1)) - \nabla\tilde u_k(q)| \le C_4 |p - q|^{\beta_1}.
\]
Thus $\|\tilde u_k\|_{C^{1,\beta_1}(\overline{B_{R/8}^+})} \le C_5$ uniformly in $k$. Covering $\Gamma_k$ by finitely many such balls and combining with interior Theorem~12.4 of~\cite{GilbargTrudinger2001} away from $\Gamma_k$ yields a uniform global bound $\|u_k\|_{C^{1,\beta_1}(\overline{\mathcal{D}_k})} \le C_5'$.
\end{enumerate}

\medskip\noindent\emph{Step A.2 (Frozen-coefficient Schauder bootstrap and unshifted endpoint convergence).}
In a fixed smooth stereographic chart, $\mathcal{D}_k$ is a $C^{2,\gamma}$ planar domain converging to $\mathcal{D}_0$ in $C^{2,\gamma}$, and~\eqref{eq:radial-pde} reads $A^{ij}(\omega, \nabla u_k)\,\partial_{ij} u_k = F(\omega, u_k, \nabla u_k)$. Freezing $a_k^{ij}(\omega) := A^{ij}(\omega, \nabla u_k(\omega)) \in C^{0,\beta_1}(\overline{\mathcal{D}_k})$ and $F_k(\omega) := F(\omega, u_k(\omega), \nabla u_k(\omega)) \in C^{0,\beta_1}(\overline{\mathcal{D}_k})$, linear Dirichlet existence~\cite[Thm.~6.14]{GilbargTrudinger2001} gives a unique solution $U_k \in C^{2,\beta_1}(\overline{\mathcal{D}_k})$ of $a_k^{ij}\partial_{ij} U_k = F_k$ with $U_k|_{\Gamma_k} = u_k|_{\Gamma_k} \in C^{2,\gamma}(\Gamma_k)$. Since $U_k - u_k \in C^2(\mathcal{D}_k) \cap C^0(\overline{\mathcal{D}_k})$ solves $a_k^{ij}\partial_{ij}(U_k - u_k) = 0$ with zero boundary values, the classical maximum principle identifies $u_k \equiv U_k \in C^{2,\beta_1}(\overline{\mathcal{D}_k})$, and the global Schauder estimate~\cite[Thm.~6.6]{GilbargTrudinger2001} gives $\|u_k\|_{C^{2,\beta_1}(\overline{\mathcal{D}_k})} \le C_6'$. In particular, $\nabla u_k$ is uniformly Lipschitz, hence uniformly in $C^{0,\gamma}(\overline{\mathcal{D}_k})$; repeating the identical frozen-coefficient Theorem~6.14 + maximum principle + Theorem~6.6 step of~\cite{GilbargTrudinger2001} at exponent $\gamma$ yields $\|u_k\|_{C^{2,\gamma}(\overline{\mathcal{D}_k})} \le C_6$ uniformly in $k$.

Pulling back via uniform $C^{2,\gamma}$ diffeomorphisms $\Phi_k : \overline{\mathcal{D}_0} \to \overline{\mathcal{D}_k}$ ($\Phi_k \to \id$ in $C^{2,\gamma}$), Arzel\`a--Ascoli and interior uniqueness $v_k \to \sqrt{1 - |x|^2}$ (Lemma~\ref{lem:barrier}) force $u_k \circ \Phi_k \to u_0$ in $C^{2,\gamma'}(\overline{\mathcal{D}_0})$ for every $\gamma' \in (0, \gamma)$. Hence $\langle P, N_k(P) \rangle \to 1 > \frac{1}{2}$ uniformly on $\overline{\Sigma_k}$, so for all large $k$ unshifted radial projection from $(0,0,0)$ yields~\eqref{eq:normal-graph} with $\|\psi_k\|_{C^{2,\gamma'}(\overline{\Stwop})} \to 0$. Finally, writing $L\psi_k = A(\psi_k, \nabla\psi_k) : \nabla^2\psi_k + B(\psi_k, \nabla\psi_k)$ on the fixed hemisphere $\overline{\Stwop}$ (with $L, A, B$ as in Lemma~\ref{lem:jacobi} and Appendix~\ref{app:w24}) and applying the global Schauder estimate with a sup-norm term~\cite[Thm.~6.6]{GilbargTrudinger2001} (where $\|\psi_k\|_{C^0} \to 0$ absorbs the 1D kernel $\operatorname{span}\{\cos\phi\}$), note that $\|\psi_k\|_{C^{2,\gamma'}} \to 0$ already implies $\|\psi_k\|_{C^{1,\gamma}} \to 0$, so $\|A(\psi_k, \nabla\psi_k)\|_{C^{0,\gamma}} = o(1)$ and $\|B(\psi_k, \nabla\psi_k)\|_{C^{0,\gamma}} = o(1)$. Combining this with $\|r_k - 1\|_{C^{2,\gamma}(\Sone)} \to 0$ and absorbing $o(1)\|\psi_k\|_{C^{2,\gamma}}$ into the left-hand side yields the endpoint convergence $\|\psi_k\|_{C^{2,\gamma}(\overline{\Stwop})} \to 0$.

\section{\texorpdfstring{$W^{2,4}$}{W2,4} Nonlinear Absorption and Auxiliary Counterexamples}\label{app:w24}

\subsection*{B.1 Proof of Lemma~\ref{lem:jacobi}(3)}

For $\mathbf{X}_\psi = (1 + \psi)\mathbf{n}$, the nonlinear remainder $\mathcal{N}(\psi) = L\psi + 2\mathcal{H}(\psi) - 2$ is quasilinear in $\nabla^2\psi$:
\[
\mathcal{N}(\psi) = A(\psi, \nabla\psi) : \nabla^2\psi + B(\psi, \nabla\psi), \qquad |A(\psi, p)| \le C(|\psi| + |p|^2), \quad |B(\psi, p)| \le C(\psi^2 + |p|^2)
\]
for $|\psi| + |p| \le \frac{1}{2}$. Substituting~\eqref{eq:decomp} into $L\psi = \mathcal{N}(\psi)$ and applying the $L^2$-orthogonal projection $\Pi^\perp$ onto $\{\cos\phi\}^\perp$ (note $Lw \perp \cos\phi$ automatically since $w = \cos\phi = 0$ on $\partial\Stwop$) yields
\[
L w = \Pi^\perp\bigl(\mathcal{N}(\psi) - 2\bar h\bigr) \quad \text{in } \Stwop, \qquad w = 0 \quad \text{on } \partial\Stwop, \qquad \langle w, \cos\phi \rangle = 0.
\]
Since $L : W^{2,4}(\Stwop) \cap W^{1,4}_0(\Stwop) \cap \{\cos\phi\}^\perp \to L^4(\Stwop) \cap \{\cos\phi\}^\perp$ is an isomorphism and $W^{2,4}(\Stwop) \hookrightarrow C^{1,1/2}(\overline{\Stwop})$ in dimension~$2$, we have $\|w\|_{C^{1,1/2}} \lesssim \|w\|_{W^{2,4}} \lesssim |\bar h| + \|\mathcal{N}(\psi)\|_{L^4(\Stwop)}$. Splitting $\mathcal{N}(\psi) = \mathcal{N}(\psi_{\mathrm{lin}}) + [\mathcal{N}(\psi) - \mathcal{N}(\psi_{\mathrm{lin}})]$ and using $\|\psi\|_{C^2} + \|\psi_{\mathrm{lin}}\|_{W^{2,4}} \le \delta_0$:
\begin{itemize}
\item $\|\mathcal{N}(\psi_{\mathrm{lin}})\|_{L^4} \lesssim (\|\psi_{\mathrm{lin}}\|_{L^\infty} + \|\nabla\psi_{\mathrm{lin}}\|_{L^\infty}^2)\|\nabla^2\psi_{\mathrm{lin}}\|_{L^4} + \|\nabla\psi_{\mathrm{lin}}\|_{L^\infty}^2 + \|\psi_{\mathrm{lin}}\|_{L^\infty}^2$;
\item $\|A(\psi, \nabla\psi) : \nabla^2 w\|_{L^4} \lesssim \delta_0\|w\|_{W^{2,4}}$;
\item $\|(A(\psi, \nabla\psi) - A(\psi_{\mathrm{lin}}, \nabla\psi_{\mathrm{lin}})) : \nabla^2\psi_{\mathrm{lin}}\|_{L^4} \lesssim \|w\|_{C^1}\|\nabla^2\psi_{\mathrm{lin}}\|_{L^4} \lesssim \delta_0\|w\|_{W^{2,4}}$;
\item $\|B(\psi, \nabla\psi) - B(\psi_{\mathrm{lin}}, \nabla\psi_{\mathrm{lin}})\|_{L^4} \lesssim \delta_0\|w\|_{C^1} \lesssim \delta_0\|w\|_{W^{2,4}}$.
\end{itemize}
Choosing $\delta_0$ sufficiently small absorbs all $C\delta_0\|w\|_{W^{2,4}}$ terms into the left-hand side, proving~\eqref{eq:w24-est}.

\subsection*{B.2 Verification of Remark~\ref{rem:aux-counterexamples}}

\begin{enumerate}
\item \emph{Compactly supported $C^\infty$ bumps:} Let $\varphi \in C_c^\infty(-1, 1)$ satisfy $0 \le \varphi \le 1$ and $\varphi(0) = 1$, and set $r_\alpha(\theta) := 1 - \alpha^4 - \alpha^{5/2}\varphi(\theta/\alpha)$. Then $\|r_\alpha - 1\|_{C^{2,1/4}(\Sone)} = O(\alpha^{1/4}) \to 0$, $\kappa_\alpha = 1 + O(\alpha^{1/2}) > 0$, $\diam \le 2 - 2\alpha^4 < 2$, $|\Omega_\alpha| < \pi$, and $L(\Omega_\alpha) < 2\pi$. Moreover, $\|\mathcal{E}(\tilde h_\alpha)\|_{L^\infty} = O(\alpha^{5/2})$, $\|\nabla\mathcal{E}(\tilde h_\alpha)\|_{L^\infty} = O(\alpha^{3/2})$, and $\|\nabla^2\mathcal{E}(\tilde h_\alpha)\|_{L^4(\Stwop)} = O(\alpha)$ (by the elliptic trace bound $W^{7/4,4}(\Sone) \to W^{2,4}(\Stwop)$ since $\|\tilde h_\alpha\|_{W^{7/4,4}(\Sone)} = O(\alpha)$). Lemma~\ref{lem:jacobi}(3) and~\eqref{eq:flux-id} yield $\|w_\alpha\|_{C^{1,1/2}} = O(\alpha^{11/4}) \ll |c_\alpha| = O(\alpha^{7/4}) \ll \alpha^{3/2}$, while the singular-integral representation of the Dirichlet-to-Neumann operator produces the strictly negative overhang
\[
(\mathcal{D}_L\tilde h_\alpha)(0) = -\frac{\alpha^{3/2}}{\pi}\,\mathrm{P.V.}\int_{-\infty}^\infty \frac{\varphi(0) - \varphi(s)}{s^2}\,ds + O(\alpha^{5/2}) < 0,
\]
forcing $N_3(0) < 0$ for all small $\alpha > 0$.
\item \emph{Finite trigonometric-polynomial truncations:} Truncating the Poisson-kernel radius $r_\alpha(\theta)$ from Theorem~\ref{thm:refutation}(2) at degree $M = \lceil 6\alpha^{-1}\log(1/\alpha)\rceil$ gives $q^M = (1-\alpha)^M \le \alpha^6$, producing a $C^3$-tail bounded by
\[
2\alpha^{7/2}\sum_{m > M} m^3 q^m = O\!\left(\alpha^{11/2}\log^3(1/\alpha)\right) = o(\alpha^5) \ll \alpha^4
\]
and a $C^0$-tail bounded by $2\alpha^{7/2}\sum_{m > M} q^m = O(\alpha^{17/2}) \ll \alpha^{9/2}$. Every leading asymptotic in the proof of Theorem~\ref{thm:refutation}(2)---including $\diam \le 2 - \frac{1}{2}\alpha^{9/2} < 2$, $|\Omega| < \pi$, $L < 2\pi$, and $N_3(0) < 0$---is preserved.
\end{enumerate}

\section{Elementary Surface-Isoperimetry-Free Variant of Theorem~\ref{thm:circumradius}}\label{app:elem-circ}

To obtain a circumradius threshold strictly above $\frac{\sqrt{3}}{2}$ without invoking the Barbosa--do Carmo surface isoperimetric inequality~\cite{BarbosaDoCarmo1978}, replace $L_{\mathrm{seg}}(s)$ in Theorem~\ref{thm:circumradius} by the circular-segment area
\[
A_{\mathrm{seg}}(s) := \bigl|B_s(0) \cap \{x > -c(s)\}\bigr| = s^2\bigl(\pi - \beta(s) + \sin\beta(s)\cos\beta(s)\bigr), \qquad s \in \left[\tfrac{\sqrt{3}}{2}, 0.89\right].
\]
Because $\frac{d}{d\beta}(\pi - \beta + \sin\beta\cos\beta) = -2\sin^2\beta < 0$ and $\beta'(s) < 0$ on $(\frac{\sqrt{3}}{2}, 0.89]$, $A_{\mathrm{seg}}$ is strictly increasing, with $A_{\mathrm{seg}}(\frac{\sqrt{3}}{2}) \approx 1.9933 < \pi R_{\max}^2 \approx 2.2843 < A_{\mathrm{seg}}(0.89) \approx 2.4360$. Let $R_{\mathrm{crit,elem}} = 0.87693602\ldots > \frac{\sqrt{3}}{2}$ be the unique root of $A_{\mathrm{seg}}(R_{\mathrm{crit,elem}}) = \pi R_{\max}^2$.

For any bounded convex $\Omega \subset \R^2$ with $R := R_{\mathrm{circ}}(\Omega) < R_{\mathrm{crit,elem}}$, define $\varepsilon_0' := \frac{1}{2}\bigl(\pi R_{\max}^2 - A_{\mathrm{seg}}(\max(R, \frac{\sqrt{3}}{2}))\bigr) > 0$. Split each rescaled exhaustion domain $\tilde\Omega = t\Omega_k \subset B_{tR}(0)$ into two cases:
\begin{itemize}
\item \emph{Case 1 ($|\tilde\Omega| \le \pi R_{\max}^2 - \varepsilon_0'$):} Theorem~\ref{thm:golden}(1) directly gives $\max \tilde v \le \Psi(\sqrt{R_{\max}^2 - \varepsilon_0'/\pi}) < \frac{1}{2}$ uniformly in $t$, and Lemma~\ref{lem:barrier-cont}(1)(b) bounds $|D\tilde v|$ on $\partial\tilde\Omega$.
\item \emph{Case 2 ($|\tilde\Omega| > \pi R_{\max}^2 - \varepsilon_0'$):} Let $x_0^* := -\frac{1}{2} - \eta(tR)$ as in Theorem~\ref{thm:circumradius}. When $tR \le \frac{\sqrt{3}}{2}$, $\pi(tR)^2 \ge |\tilde\Omega| > A_{\mathrm{seg}}(\frac{\sqrt{3}}{2}) \approx 1.9933$ forces $tR > 0.79 > \frac{1}{2} = |x_0^*|$; when $tR > \frac{\sqrt{3}}{2}$, $|x_0^*| = c(tR) < 0.80 < \frac{\sqrt{3}}{2} < tR$. Thus $x_0^* \in (-tR, 0)$ always, and $|B_{tR}(0) \cap \{x > 0\}| = \frac{\pi}{2}(tR)^2 < 1.25 < A_{\mathrm{seg}}(\frac{\sqrt{3}}{2}) < |\tilde\Omega|$ forces $x_{\tilde p} < 0$. By area monotonicity, $|B_{tR}(0) \cap \{x > x_{\tilde p}\}| - |B_{tR}(0) \cap \{x > x_0^*\}| > \varepsilon_0'$. Since $\frac{d}{dx_p}|B_{tR}(0) \cap \{x > x_p\}| = -2\sqrt{(tR)^2 - x_p^2} \in [-2R, 0]$, we immediately obtain the uniform gap $\delta_2'(R) := \frac{\varepsilon_0'}{2R} > 0$, i.e.\ $x_{\tilde p} \le -\frac{1}{2} - \eta(tR) - \delta_2'(R)$, and the identical slice argument of Theorem~\ref{thm:circumradius} (Case~2) completes the proof via Lemma~\ref{lem:barrier-cont}.
\end{itemize}


\begin{thebibliography}{99}

\bibitem{BarbosaDoCarmo1978}
J.~L. Barbosa and M.~do Carmo,
\emph{A proof of a general isoperimetric inequality for surfaces},
Math.\ Z.\ \textbf{162} (1978), 245--261.

\bibitem{Bieberbach1915}
L.~Bieberbach,
\emph{\"Uber eine Extremaleigenschaft des Kreises},
Jahresber.\ Dtsch.\ Math.-Ver.\ \textbf{24} (1915), 247--250.

\bibitem{GilbargTrudinger2001}
D.~Gilbarg and N.~S. Trudinger,
\emph{Elliptic Partial Differential Equations of Second Order},
reprint of the 1998 edition, Springer-Verlag, Berlin, 2001.

\bibitem{Giusti1978}
E.~Giusti,
\emph{On the equation of surfaces of prescribed mean curvature: existence and uniqueness without boundary conditions},
Invent.\ Math.\ \textbf{46} (1978), 111--137.

\bibitem{Heinz1969}
E.~Heinz,
\emph{On the nonexistence of a surface of constant mean curvature with finite area and prescribed rectifiable boundary},
Arch.\ Ration.\ Mech.\ Anal.\ \textbf{35} (1969), 249--252.

\bibitem{Lopez1999}
R.~L\'opez,
\emph{Constant mean curvature surfaces with boundary in Euclidean three-space},
Tsukuba J.\ Math.\ \textbf{23} (1999), no.~1, 27--36.

\bibitem{Lopez2001}
R.~L\'opez,
\emph{Constant mean curvature graphs on unbounded convex domains},
J.\ Differential Equations \textbf{171} (2001), no.~1, 54--62.

\bibitem{Lopez2002}
R.~L\'opez,
\emph{An existence theorem of constant mean curvature graphs in Euclidean space},
Glasg.\ Math.\ J.\ \textbf{44} (2002), no.~3, 455--461.

\bibitem{Lopez2013}
R.~L\'opez,
\emph{Constant Mean Curvature Surfaces with Boundary},
Springer Monographs in Mathematics, Springer, Heidelberg, 2013.

\bibitem{Lopez2025}
R.~L\'opez,
\emph{Open problems on compact constant mean curvature surfaces with boundary},
in \emph{Recent Advances in Differential Geometry and Related Areas},
Contemp.\ Math.\ \textbf{821}, Amer.\ Math.\ Soc., Providence, RI, 2025, pp.~105--118;
\url{https://arxiv.org/abs/2505.01143}

\bibitem{LopezMontiel1996}
R.~L\'opez and S.~Montiel,
\emph{Constant mean curvature surfaces with planar boundary},
Duke Math.\ J.\ \textbf{85} (1996), no.~3, 583--604.

\bibitem{Montiel2001}
S.~Montiel,
\emph{A height estimate for $H$-surfaces and existence of $H$-graphs},
Amer.\ J.\ Math.\ \textbf{123} (2001), no.~3, 505--514.

\bibitem{Ripoll2001}
J.~Ripoll,
\emph{Some characterization, uniqueness and existence results for Euclidean graphs of constant mean curvature with planar boundary},
Pacific J.\ Math.\ \textbf{198} (2001), no.~1, 175--196.

\bibitem{Serrin1969}
J.~Serrin,
\emph{The problem of Dirichlet for quasilinear elliptic differential equations with many independent variables},
Philos.\ Trans.\ R.\ Soc.\ Lond.\ Ser.\ A \textbf{264} (1969), 413--496.

\bibitem{Steffen1976}
K.~Steffen,
\emph{On the existence of surfaces with prescribed mean curvature and boundary},
Math.\ Z.\ \textbf{146} (1976), 113--135.

\bibitem{Wente1969}
H.~C. Wente,
\emph{An existence theorem for surfaces of constant mean curvature},
J.\ Math.\ Anal.\ Appl.\ \textbf{26} (1969), 318--344.

\end{thebibliography}
\end{document}